\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype,booktabs,tabularx,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Critical orders of the Mittag-Leffler function at a fixed real argument},
 pdflang={en},pdfauthor={Daniel Kmita and Carlos Lizama},
 pdfsubject={Monotonicity, critical orders, and bifurcations of the Mittag-Leffler function},
 pdfkeywords={Mittag-Leffler function, order derivative, critical points, fractional calculus}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\mathrm d}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\usepackage[font=small,labelfont=bf]{caption}
\begin{document}
\begin{center}
{\LARGE\bfseries Critical orders of the Mittag--Leffler function\\[3pt] at a fixed real argument\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
Corresponding author: Daniel Kmita \enspace\textperiodcentered\enspace \href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}
\begin{abstract}
Can a single observation determine the order of a fractional relaxation equation? We prove that, for orders between zero and one, the answer at unit time depends on a sharp threshold in the relaxation coefficient. At or above this threshold, each possible observation identifies a unique order. Below it, a whole interval of observations is consistent with two distinct orders. We obtain this criterion by determining how the Mittag--Leffler function varies with its order at a fixed real argument. We then locate the first new pair of extrema as the order ranges over the entire positive axis. For large negative arguments, we show that the number of stationary points grows in proportion to the square root of the magnitude of the argument.
\end{abstract}


\section{Introduction}
Suppose that a quantity starts at one and relaxes over time. We know the coefficient in its evolution equation and can measure the quantity exactly at time one. Can we recover the order of the time derivative from that single value? Even for the simplest fractional relaxation equation, two different orders can give precisely the same measurement. We determine when this ambiguity occurs.

Let $x>0$ be the known coefficient and let $\alpha$ be the unknown order, with $0<\alpha<1$. Write \({}^{C}D_{0+}^{\alpha}\) for the Caputo derivative of order $\alpha$ with initial time zero. The scalar problem and its solution are
\[
 {}^{C}D_{0+}^{\alpha}u(t)=-x u(t),\qquad u(0)=1,
 \qquad u(t)=E_\alpha(-xt^\alpha).
\]
Here $E_\alpha$ denotes the Mittag--Leffler function. For any real argument $\lambda$, we study the function of the order given by
\begin{equation}\label{eq:def}
 f_\lambda(\alpha)=E_\alpha(\lambda)
   =\sum_{k=0}^{\infty}\frac{\lambda^k}{\Gamma(1+k\alpha)},
 \qquad \alpha>0 .
\end{equation}
At unit time the factor $t^\alpha$ equals one, so the observation is simply $f_{-x}(\alpha)$. The decay of $u$ in time for a given order is well understood \cite{GKMR,Mainardi,Pollard}. To recover the order, we must compare solutions of different orders at the same time.

We prove that a single threshold $\xi=0.7412776\ldots$ separates the two possibilities. It is the unique positive $x$ for which the derivative of $f_{-x}$ with respect to the order vanishes at $\alpha=1$. Our main result for the observation problem is
\[
 \alpha\longmapsto E_\alpha(-x)\ \text{is one-to-one on }(0,1)
 \qquad\Longleftrightarrow\qquad x\ge\xi .
\]
For $x\ge\xi$ the response decreases strictly with the order. For $0<x<\xi$ it decreases to a unique minimum and then increases. The endpoint values are $(1+x)^{-1}$ at order zero by continuity and $e^{-x}$ at order one. Every reading strictly between the minimum and $e^{-x}$ occurs exactly twice on $(0,1)$. Thus one reading suffices when $x=1$. When $x=1/2$, even an exact reading can leave two possibilities. Knowing on which side of the minimum the order lies resolves the ambiguity.

The amount of information in a single observation varies considerably across inverse problems. Jin and Kian \cite{JinKian,JKsingle} use a time trace at one boundary point. Hong, Jin and Kian \cite{HJK} recover a piecewise constant spatial order from the boundary flux generated by one excitation. Here the data consist of one real number. The observation time matters because, away from unit time, the unknown order also enters the argument of $E_\alpha$ \cite{AS}.

Our classification answers a question of Boudabsa and Simon \cite[Conjecture~5]{BS}. They asked whether $f_\lambda$ is non-increasing on $(0,1)$ for each real $\lambda$. Ferreira and Simon \cite[Remark~7(a)]{FS} observed that the coefficient of $\lambda$ in the series already obstructs such an ordering. Our criterion settles the negative arguments. For $\lambda\ge1$ the function decreases strictly, for $0<\lambda<1$ it has a unique maximum, and for $\lambda=0$ it is constant.

A \emph{critical order} is a positive $\alpha$ at which $f_\lambda'(\alpha)=0$. Al-khateeb \cite{Alkhateeb} proved uniqueness of the critical order in $(0,1)$ for sufficiently small nonzero arguments. We extend uniqueness to the whole positive order axis for every $0<|\lambda|<1$. As $x$ increases from zero to one, the minimizing order for $\lambda=-x$ crosses one precisely at $x=\xi$.

Allowing the argument to vary with the order leads to different comparisons \cite{CFS,Simon}. In the revised version of \cite{FS}, Castillo, Ferreira and Simon \cite[Theorems~2 and~3]{CFS} compare responses as functions of time. At unit time their results include the decrease for $\lambda\ge1$ on $(0,2)$ and for $\lambda=-1$ on $(0,1)$.

A further connection comes from the complex modulus estimates of Garrappa, Gerhold, Popolizio and Simon \cite{GGPS}. We show that the same $\xi$ gives the largest vertical strip on which $|E_\alpha(z)|\ge e^{\Rea z}$ for every $\alpha\ge1$. Its boundaries are $\Rea z=-\xi$ and $\Rea z=0$.

How many critical orders can a fixed argument produce? Classical work counts zeros as the argument varies \cite{PS,Wiman} or as time advances in a fractional oscillation \cite{GM}. We fix $\lambda=-x<0$ and count distinct zeros of the order derivative over all $\alpha>0$. Write $N(x)$ for this count. We prove that it first changes at $x_*\approx12.303761227$. Below $x_*$ there is only the original minimum. At $x_*$ a stationary inflection appears, and just above $x_*$ it gives rise to a local minimum and a local maximum. We give an exact counting formula and prove the asymptotic law
\[
                   N(x)\sim\frac{\sqrt{x}}{\pi}\qquad(x\to\infty).
\]
Every fixed interval $[2,B]$ with $B>2$, however short, contains a proportion of the critical orders that tends to one.

\medskip
\noindent\textit{Proof outline.}
We differentiate the series with respect to the order \cite{Apelblat,RGM}. For positive arguments a comparison of coefficients shows that every critical point is a strict maximum. For negative arguments a positive integral kernel transfers an inequality at order one to lower orders. A unimodality argument then shows that every critical point below order one is a strict minimum. This is why the sign of the derivative at one decides whether the observation determines the order.

To count all critical orders, we first confine them to a finite interval and apply the formula of Hungerb\"uhler and Wasem \cite{HW}, which counts a multiple zero once. We isolate the original minimum and control the curvature of the order derivative near its first tangency to zero. For large $x$, a contour integral separates two oscillatory terms from the remainder. Their phase determines the leading count, their amplitude controls the contribution below order two, and Jensen's formula bounds the contribution from large orders.

\section{Main results}\label{sec:results}

We now give the full classification for the function $f_\lambda$ defined in \eqref{eq:def}. We use $a$ for the order $\alpha$ in the proofs. For $x>0$ write $F(a,x)=E_a(-x)$ and $G=\partial_a F$. Let $N_I(x)$ count the distinct zeros of $G(\cdot,x)$ in $I$, and let $N(x)=N_{(0,\infty)}(x)$. Thus a stationary inflection counts as one critical point. Write $\gamma$ for Euler's constant and characterize the threshold $\xi=0.7412776\ldots$ by
\begin{equation}\label{eq:xi}
 \sum_{n\ge1}\frac{\xi^n}{n(n+1)!}=1-\gamma .
\end{equation}
The left side increases from zero and exceeds $1-\gamma$ at $3/4$.

\begin{theorem}[Classification at fixed argument]\label{th:class}
The critical points of $\alpha\mapsto E_\alpha(\lambda)$ have the counts and types in Table~\ref{tab:classification}. As $|\lambda|$ increases on the negative axis, the count first changes at $\lambda_*\approx-12.303761227$, where the order derivative has a double zero. All extrema in the rows with an explicit finite count are nondegenerate.
\end{theorem}

\begin{table}[!ht]
\centering
\captionsetup{justification=centering}
\caption{Distinct critical points of $\alpha\mapsto E_\alpha(\lambda)$ on $0<\alpha<\infty$.}\label{tab:classification}
\vspace{3pt}
\small
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{.98\linewidth}{@{}l c >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Argument} & \shortstack{\textbf{Total critical}\\\textbf{points}} & \textbf{Behavior as $\alpha$ increases}\\
\midrule
$\lambda\ge1$ & $0$ & Strictly decreases throughout.\\[2pt]
$0<\lambda<1$ & $1$ & Increases to its global maximum, then decreases.\\[2pt]
$\lambda=0$ & $\infty$ & Is constant, with value $1$. Every order is critical.\\
\midrule
$\lambda_*<\lambda<0$ & $1$ & Decreases to its global minimum, then increases.\\[2pt]
$\lambda=\lambda_*$ & $2$ & Decreases through a stationary inflection to its global minimum, then increases.\\[2pt]
$-25/2\le\lambda<\lambda_*$ & $3$ & Decreases to a local minimum, increases to a local maximum, decreases to its global minimum, then increases.\\[2pt]
$\lambda<-25/2$ & $N(-\lambda)$ & Decreases initially and increases eventually. Theorem~\ref{th:rule} gives the exact count and the intervening changes of direction.\\
\bottomrule
\end{tabularx}
\end{table}

In the one-minimum row, the minimizing order lies below $1$ for $-\xi<\lambda<0$, equals $1$ at $\lambda=-\xi$, and lies above $1$ for $\lambda_*<\lambda<-\xi$. For every $\lambda<-\xi$ all critical orders exceed $1$. In the three-point row the first two orders lie below $3/2$ and the global minimum occurs above $2$. The three simple critical points persist in a neighborhood of $\lambda=-25/2$.

\begin{corollary}[Monotonicity below order one]\label{cor:mono}
The map $\alpha\mapsto E_\alpha(\lambda)$ is non-increasing on $(0,1)$ if and only if
\[
 \lambda\in(-\infty,-\xi]\,\cup\,\{0\}\,\cup\,[1,\infty).
\]
\end{corollary}

The same threshold determines where the exponential gives a lower bound for the modulus, uniformly over all orders $\alpha\ge1$.

\begin{proposition}[A sharp vertical strip for the exponential lower bound]\label{prop:modulus}
For $s\in\R$ one has
\[
 \bigl|E_\alpha(s+iy)\bigr|\ge e^s \quad\text{for all }\alpha\ge1,\ y\in\R
 \qquad\Longleftrightarrow\qquad -\xi\le s\le0 .
\]
On this strip equality holds for $\alpha=1$ and every $y\in\R$. More generally, for $0<x<1$ let $m(x)$ be the unique minimizing order of $\alpha\mapsto E_\alpha(-x)$. Then
\[
 \inf_{\substack{\alpha\ge1\\y\in\R}}\bigl|E_\alpha(-x+iy)\bigr|
 =
 \begin{cases}
 e^{-x}, & 0<x\le\xi,\\
 E_{m(x)}(-x), & \xi<x<1.
 \end{cases}
\]
\end{proposition}

For the count at an arbitrary negative argument, fix $x>0$ and set $g(a)=G(a,x)$. Use $d=1/4$ and let $A$ be the least integer $n\ge3$ for which $(1+n)^n>4x$. All critical orders lie in $(d,A)$, and the signs of $g$ at the two endpoints are opposite.

\begin{theorem}[Counting critical orders]\label{th:rule}
For $\alpha\mapsto E_\alpha(-x)$, the Hungerb\"uhler--Wasem formula \cite[Theorem~2.4]{HW} takes the form
\begin{equation}\label{eq:count}
 N(x)=\frac{1}{\pi}\left\{
 \int_d^A\frac{g'(a)^2-g(a)g''(a)}{g(a)^2+g'(a)^2}\,\dd a
 +\left[\arctan\frac{g'(a)}{g(a)}\right]_{d}^{A}
 \right\}.
\end{equation}
Use the principal arctangent and extend the integrand by continuity at multiple zeros. Section~\ref{sec:phase} also recovers the types and values in order. On each compact subinterval of $x>0$ the count changes at only finitely many parameters.
\end{theorem}

\begin{theorem}[Growth of the total count]\label{th:count}
For every $\varepsilon>0$ the number of distinct critical orders satisfies
\[
 N(x)=\frac{\sqrt{x}}{\pi}+O_\varepsilon(x^\varepsilon)
 \qquad(x\to\infty).
\]
\end{theorem}

The leading term comes from orders above $2$. To state the finer counts, write $L=\log x$ and $S(L)=\tfrac32L+\log L-\log4$. For each fixed $B>2$, Section~\ref{sec:asym} proves
\begin{align}
 N_{(0,2)}(x)&=\frac{L S(L)}{\pi^2}+O(1),\label{eq:lower-count}\\
 N_{[2,B]}(x)&=\frac{\sqrt{x}-x^{1/B}\sin(\pi/B)}{\pi}+O_B(1).
 \label{eq:upper-count}
\end{align}

\section{Location of critical orders and bifurcations}\label{sec:location}
Let $\psi=\Gamma'/\Gamma$, and let $b$ be the positive zero of $\psi(1+b)$. We have $b<1/2$ since $\psi(3/2)=2-\gamma-2\log2>0$. For $0<\lambda<1$, the maximizing order lies in $(0,b)$. For $0<x<1$, the unique minimizing order of $F(\cdot,x)$ lies in $(b,7/5)$.

\begin{proposition}[The minimizing order]\label{prop:loc}
Let $m(x)$ be the unique minimizing order of $\alpha\mapsto E_\alpha(-x)$ for $0<x<1$. Then $m$ is real analytic, $m(\xi)=1$ and $m'(\xi)>0$. On $1\le x\le25/2$, order $8/5$ is critical at exactly one parameter $x_{8/5}\in(2,3)$, and order $2$ at exactly one parameter $x_2\in(5,6)$.
\end{proposition}

\begin{proposition}[The first bifurcation]\label{prop:firstfold}
Let $x_*=-\lambda_*$ and let $a_*$ be its double critical order. Then
\[
 12.30376122692<x_*<12.30376122700.
\]
As $x$ increases through $x_*$, a local minimum and a local maximum appear, in that order. Their locations satisfy $a_\pm(x)=a_*\pm c_*\sqrt{x-x_*}+O(x-x_*)$ for a constant $c_*>0$ given in~\eqref{eq:fold-coeff}.
\end{proposition}

\begin{proposition}[Bifurcations near order two]\label{prop:latefold}
Fix $B>2$. For sufficiently large $x$, all multiple critical orders in $(0,B]$ belong to one sequence of ordinary folds $(a_n,x_n)$, indexed by all sufficiently large integers. Each fold creates a local maximum followed by a local minimum as $x$ increases. With $\ell_n=2\log(2\pi n)$ and $L_n=\log x_n$, their locations satisfy
\begin{align*}
 \sqrt{x_n}&=2\pi n-\ell_n S(\ell_n)/\pi-\pi/2+o(1),\\
 a_n&=2-\frac{4}{\pi\sqrt{x_n}}\big(S(L_n)+o(1)\big).
\end{align*}
\end{proposition}

\section{The counting rule and the critical values}\label{sec:phase}
\subsection{Locating all critical orders}
The counting identity applies on a finite interval. We show here that $g<0$ for $0<a\le d$ and $g>0$ for $a\ge A$, so the count on $(d,A)$ is exhaustive. Let $q(t)=1/\Gamma(1+t)$. The digamma series gives
\[
 \frac{\psi(1+t)}{t-b}=\sum_{j\ge1}\frac1{(j+t)(j+b)}
     =\int_0^1 u^t\,\dd\nu(u),\qquad
 \dd\nu(u)=\sum_{j\ge1}\frac{u^{j-1}}{j+b}\,\dd u.
\]
Define $J(a,x)=\int_0^1E_a(-xu^a)\,\dd\nu(u)$. Coefficient comparison using
$q'(t)=(b-t)q(t)\int u^t\,\dd\nu(u)$ yields
$G=(b-a)xJ_x-ax^2J_{xx}$. By Pollard's theorem \cite{Pollard}, $J_x<0<J_{xx}$ for $0<a\le1$. Strictness follows from the Laplace representation of a nonconstant completely monotone function. Hence $G<0$ for $a\le b$, and $b>1/4$ follows from $\psi(5/4)=4-\gamma-\pi/2-3\log2<0$.

For $a\ge3$ the order derivative series alternates from a positive first term. The magnitudes $v_k=kx^k\psi(1+ka)/\Gamma(1+ka)$ satisfy
\begin{equation}\label{eq:tail}
    v_{k+1}/v_k\le 4x/(1+a)^{\lfloor a\rfloor}.
\end{equation}
Indeed $\psi(1+ka)>1$ and $\psi(1+(k+1)a)-\psi(1+ka)\le\log(1+1/k)$ by $\psi'(1+t)\le1/t$. Apply the gamma recurrence for $\lfloor a\rfloor$ steps and use the increase of $\Gamma$ beyond $2$. Thus $G>0$ for $a\ge A$. Stirling's formula gives $|1/\Gamma(1+ka)|\le\exp(-k\Re(a)\log k+O(k))$ on compact subsets of $\Re a>0$. The function and its order derivatives are jointly holomorphic in $a,x$ there. The two endpoint signs then give finiteness of $N(x)$.

\subsection{Counting distinct zeros and recovering their types}
\begin{proof}[Proof of Theorem~\ref{th:rule}]
Write $H=(g'^2-gg'')/(g^2+g'^2)$. If $g(t)=(t-r)^m v(t)$ with $v(r)\ne0$, cancelling $(t-r)^{2m-2}$ gives a real analytic extension with $H(r)=1/m$. On the complement of the zeros put $u=\arctan(g'/g)$, using the principal arctangent. Then $u'=-H$. Since $g'/g=m/(t-r)+v'/v$, the one-sided limits of $u$ at $r$ are $-\pi/2$ and $\pi/2$, in that order. Thus every distinct zero contributes one jump of size $\pi$. Integrating from $d$ to $A$ proves~\eqref{eq:count}.

\smallskip\noindent\emph{Types and critical values.}
To keep track of the order of the zeros, put
\begin{equation}\label{eq:ph}
 \Phi(t)=\tfrac12+\pi^{-1}\left(\int_d^t H(s)\,\dd s-u(d)\right).
\end{equation}
If $t$ lies strictly between the $j$th and $(j+1)$st zeros, then $\Phi(t)=j+1/2-u(t)/\pi\in(j,j+1)$, with $d$ and $A$ serving as outer endpoints. In particular $N(x)=\lfloor\Phi(A)\rfloor$. For $0\le j\le N(x)$ define the increment
\begin{equation}\label{eq:increments}
 D_j=\int_d^A \mathbf1_{(j,j+1)}(\Phi(t))\,g(t)\,\dd t .
\end{equation}
This is the change in $F(\cdot,x)$ across the corresponding interval. It is nonzero and has the sign of $g$ there. At the $j$th zero, successive signs $(-,+)$ give a minimum and $(+,-)$ a maximum. Equal signs give an even-order zero of $g$, hence a stationary inflection of $F$. The critical value there is $F(d,x)+\sum_{i=0}^{j-1}D_i$.

Since $g$ starts negative and ends positive, the number of minima exceeds the number of maxima by one. The smallest critical value is the global minimum. Using the endpoint limits in Section~\ref{sec:endpoints}, the supremum is the larger of $1$ and the largest critical value.

\smallskip\noindent\emph{Local finiteness of changes in the count.}
Fix $x_0>0$ and a common $A$ on a compact neighborhood. Choose a conjugation-symmetric rectangle with real projection $[d,A]$ and boundary $C$ avoiding all zeros at $x_0$. The same boundary stays regular on a smaller parameter interval $I$. The residue moments
\[
 p_j(x)=\frac1{2\pi i}\int_C z^j\frac{G_a(z,x)}{G(z,x)}\,\dd z
\]
are real analytic there, and $n=p_0$ is constant. The signature of the real symmetric matrix $(p_{i+j})_{0\le i,j<n}$ equals $N(x)$. Indeed its quadratic form on real polynomials $P$ of degree $<n$ is $\sum m_z P(z)^2$ over distinct enclosed zeros. Interpolation gives independent values at the real zeros and independent complex values at one member of each conjugate pair. A real zero contributes one positive direction, and a conjugate pair contributes one positive and one negative direction. If $r$ is the maximum rank on $I$, the sum of the squares of all $r$-rowed minors is real analytic and nonzero somewhere. Off its isolated zeros, the signature is locally constant. A finite subcover gives the compact-interval assertion.
\end{proof}

\subsection{Counting extrema by parity}
The increments already distinguish maxima, minima and stationary inflections. A weighted version of the count gives the number of extrema directly. Here $u=\arctan(g'/g)$ off the finite zero set. For continuous integrands in \eqref{eq:increments}, replace the indicator by $\max(0,1-|2(\Phi(t)-j)-1|)$. This preserves the signs. To count only extrema, define
\begin{align*}
\mathcal L(w)&=\frac1\pi\left([wu]_d^A+\int_d^A(wH-w'u)\,\dd t\right),\\
 W(t)&=\tfrac12\big(1-\cos(\pi H(t)/(H(t)^2+g(t)^2))\big).
\end{align*}
Integration by parts gives $\mathcal L(w)=\sum_{g(r)=0}w(r)$ for $w\in C^1[d,A]$. At a zero of multiplicity $m$ the argument of the cosine in $W$ is $\pi m$. Thus $K=\mathcal L(W)$ is the number of extrema, with $(K+1)/2$ minima, $(K-1)/2$ maxima and $N-K$ stationary inflections.

\subsection{A polynomial form of the count}
Boundary data on a single complex circle also determine the count. The construction first recovers the power sums of the enclosed zeros and then applies a real polynomial root count. Put $h(z)=G((A+d)/2+(A-d)z/2,x)$. For $z=e^{i\theta}$ define
\[
 s_k=\frac1\pi\int_0^{2\pi}\cos(k\theta)
 \left(\Rea\frac{zh'(z)}{h(z)}-k\log|h(z)|\right)\,\dd\theta,\quad k\ge0,
\]
omitting the logarithm for $k=0$. A zero-free factor on the closed disk has a holomorphic logarithm there and Fourier orthogonality annihilates its contribution. A factor $z-v$ with $|v|<1$ contributes $2$ at $k=0$ and $2\Rea(v^k)$ at $k\ge1$, by expanding $z/(z-v)$ and $\log|z-v|$. For $|v|=1$ these contributions are halved, since $\Rea[z/(z-v)]=1/2$ away from $v$ and the Fourier coefficients of $\log|z-v|$ are its radial limits in $L^1$. The latter follows by domination by a constant plus $|\log|\sin((\theta-\arg v)/2)||$. This proves integrability even for a zero on the circle.

By conjugation symmetry, $(s_k)$ are power sums with doubled interior multiplicities and ordinary boundary multiplicities. Newton's identities produce a monic real polynomial of degree $s_0$, with coefficients $c_0=1$ and $c_j=-j^{-1}\sum_{k=1}^j s_k c_{j-k}$. Write its square-free decomposition as $\prod_j S_j^j$. Neither real point on the boundary is a zero. Hence, denoting the Sturm real-root count by $\mathcal R$,
\[
 N=\mathcal R\left(\prod_j S_j\right),\qquad
 K=\mathcal R\left(\prod_{j\equiv2\pmod4} S_j\right).
\]
Indeed an order zero of multiplicity $m$ has polynomial multiplicity $2m$, and it gives an extremum precisely when $m$ is odd.

\section{Uniqueness of the critical order}\label{sec:unit}
\subsection{The maximum at a positive argument}
Put $P(a,z)=E_a(z)$ and $g(t)=1/\Gamma(1+t)$. The two lemmas following the proof control, respectively, the first and second order derivatives at the comparison point $z=e^{-9a/4}$.

\begin{proof}[Proof of Theorem~\ref{th:class} for $\lambda\ge0$]
For $a\ge b$, every coefficient $kg'(ka)$ of $P_a$ is nonpositive, and those with $k\ge2$ are negative. Now fix $0<a<b$ and put $q=e^{-9a/4}$. Lemmas~\ref{lem:p1} and~\ref{lem:p2} give
\[
 P_a(a,q)<0,\qquad P_{aa}(a,q)<0.
\]
In the series for $P_a$, the coefficients change sign once, from positive to negative. If $j$ separates the two signs, division by $z^j$ makes every term non-increasing in $z$. Thus $P_a(a,z)<0$ for $z\ge q$. In the series for $P_{aa}$ the sign change is from negative to positive. Dividing this series at its sign change gives $P_{aa}(a,z)<0$ for $0<z\le q$. In particular every zero of $P_a(\cdot,z)$ is a simple zero with negative derivative.

If $0<z<1$, boundedness of $g'$ permits passage to the limit in the series, giving $P_a(0+,z)=\gamma z/(1-z)^2>0$. The sign at $b$ now gives a unique global maximum in $(0,b)$. For $z\ge1$, the inequality $z>q$ gives strict decrease also on $(0,b)$. Finally $P(a,0)=1$ for every $a$.
\end{proof}

\begin{lemma}[First derivative at the comparison point]\label{lem:p1}
For $0<h\le1/2$, one has $P_a(h,e^{-9h/4})<0$.
\end{lemma}
\begin{proof}
Put $c=9/4$ and $f(t)=te^{-ct}g'(t)$. Then $hP_a(h,e^{-ch})=\sum_{k\ge1}f(kh)$. Its positive part is supported in $[0,b]$.
The tangent to $\log\Gamma$ at 1 yields $g(t)\le e^{\gamma t}$, and concavity of
$\psi$ yields $\psi(1+t)\ge-\gamma+4(1-\log2)t$ for $0\le t\le1/2$.
On $0\le t\le b$ this gives
\[
 f(t)\le\frac{t(0.578-1.2t)}{1+1.65t}<0.051.
\]
The last inequality follows from $(0.578-0.051\cdot1.65)^2<4(1.2)(0.051)$.
For $t>b$, $-f(t)=te^{-ct}g(t)\psi(1+t)$ is log-concave. All the factors
are log-concave, since $\psi$ is positive and concave there. Hence the
minimum on a compact subinterval is bounded below by the smaller endpoint value.

On the three consecutive half-open intervals
$[3/4,5/4),[5/4,7/4),[7/4,9/4)$, lower bounds for $-f$ are respectively
$0.032,0.015,0.005$. Here are details for these elementary constants.
At $t=3/4,5/4,7/4,9/4$, lower bounds for $\psi(1+t)$ are, respectively,
$0.245,0.57,0.81,1$. Use
$\psi(3/4)=-\gamma+\pi/2-3\log 2$,
$\psi(1/4)=-\gamma-\pi/2-3\log 2$ and the recurrence.
Lower bounds for $g(t)$ at these points are $1,4/5,4/7,16/45$ by
log-convexity of $\Gamma$ between 1 and 2 and its recurrence.
Substitution in $te^{-ct}g(t)\psi(1+t)$ gives the asserted lower bounds.

Set $m=\lfloor1/(2h)\rfloor\ge1$. At most $m$ positive lattice points
$kh$ can have $f(kh)>0$. Each of the three half-open intervals contains at
least $m$ lattice points. Their combined negative contribution exceeds
$m(0.032+0.015+0.005)>0.051m$ in absolute value.
\end{proof}

\begin{lemma}[A linear majorant for the second derivative]\label{lem:p2}
The function $g''$ has a single zero $r\in(7/5,3/2)$ on $[0,\infty)$. It is negative before $r$ and positive after $r$. Moreover $P_{aa}(h,e^{-9h/4})<0$ for $0<h\le1/2$.
\end{lemma}
\begin{proof}
We first locate the zero, then construct a linear majorant $g''(t)\le A(t-r)$ to bound $h^2P_{aa}(h,e^{-ch})=\sum_{k\ge1}(kh)^2e^{-ckh}g''(kh)$ at $c=9/4$.
For $0\le t\le b$, the identity $g''/g=\psi(1+t)^2-\psi'(1+t)$ gives a negative quotient because
$|\psi(1+t)|\le\gamma$ and $\psi'(1+t)>1/(1+t)>2/3$. Beyond $b$ the quotient
is strictly increasing since $\psi>0$, $\psi'>0$, $\psi''<0$, and tends to infinity.
At $5/2$ one has
\begin{align*}
0.703 &< \psi(5/2)=8/3-\gamma-2\log2<0.704,\\
 0.490 &< \psi'(5/2)=\pi^2/2-4-4/9<0.491 .
\end{align*}
These show that $g''(3/2)>0$. At $12/5$ the digamma value is below
$0.704-0.1(0.490)$, and the trigamma value exceeds $0.490$. Thus $r>7/5$.

The Weierstrass product puts $g$ in the Laguerre--P\'olya class.
This class is closed under differentiation and removing a real zero,
so $H(t)=g''(t)/(t-r)$ is positive and log-concave on $[0,\infty)$.
Indeed, real-rooted polynomials satisfy $(H')^2-HH''\ge0$ on the real axis,
and the inequality passes to locally uniform limits. Removal of a simple
zero is also seen by dividing real-rooted polynomial approximants by
their corresponding convergent linear factor.

We show $H(0)>H(r)$. First $H(0)=(\pi^2/6-\gamma^2)/r>0.87$.
At $t=r$ the derivative of $g$ does not contribute to $g'''$ when differentiating
$g(\psi^2-\psi')$. With the polygammas evaluated at $1+r$,
\[
 H(r)=g'''(r)=g(r)(2\psi\psi'-\psi'')<
 0.846\left(2(0.704)(0.534)+0.275\right)<0.87.
\]
For the bounds, $g(r)\le e^{-(r-1)(1-\gamma)}$ follows from the tangent at 2.
The polygamma series give $\psi'(12/5)\le(25/24)^2\psi'(5/2)<0.534$ and
$-\psi''(12/5)\le(25/24)^3[-\psi''(5/2)]<0.275$.
For the last inequality bound $-\psi''(5/2)$ by
$2\sum_{j=0}^3(5/2+j)^{-3}+(11/2)^{-2}<0.242$.

By log-concavity, $H(t)\ge H(r)$ on $[0,r]$ and $H(t)\le H(r)$ for $t\ge r$.
Multiplying by $t-r$ gives the majorant with $A=H(r)$.
Finally, for $v=ch\le9/8$, summing the geometric moments gives
\[
 \frac{\sum_{k\ge1}(kh)^3e^{-ckh}}{\sum_{k\ge1}(kh)^2e^{-ckh}}
   =h\frac{\cosh v+2}{\sinh v}<\frac75.
\]
Indeed $\sinh v\ge v+v^3/6$ and $\cosh v\le 1+v^2/2+v^4/20$. In the latter
bound the tail beginning at $v^4/24$ has successive ratios at most
$(9/8)^2/30$. Hence $v(\cosh v+2)/\sinh v\le3+v^4/20<(7/5)c$.
The majorant for $g''$ now gives the strict sign.
\end{proof}

\subsection{A single crossing as the argument varies}
The next two lemmas rule out a maximum below order one at a negative argument. The first controls $G_x$ at a zero. Combined with the second, it fixes the sign of $G_a$ there. The unimodality needed here concerns a tilted distribution arising from the order derivative. For unimodality and log-concavity of the related Wright densities, see Ferreira and Simon \cite{FSW}.

\begin{lemma}\label{lem:direction}
For $0<a\le1$, $G(a,x)<0$ whenever $x\ge1$. At any zero of $G(a,\cdot)$ one has $G_x\le0$.
\end{lemma}
\begin{proof}
Put $g(t)=1/\Gamma(1+t)$. Let $b$ be the positive zero of $\psi(1+t)$ ($0.46<b<0.47$). Define the entire
function $D(t)=g'(t)/(b-t)$ with its removable value at $t=b$.
Its negative zeros are $-\rho_n=-n-\delta_n$ with $0<\delta_n<1$, $n\ge1$.
Indeed $\psi$ increases between consecutive poles, and its series has strictly
positive imaginary part in the upper half-plane. At the zeros of $g$, $g'$ is
nonzero. The recurrence gives $\psi(-n-\delta_n)=1/(n+\delta_n)>0$, so
$\delta_{n+1}>\delta_n$. Hadamard factorization for this entire function
of order one gives
\[
 D(t)=D(0)e^{ct}\prod_{n\ge1}(1+t/\rho_n)e^{-t/\rho_n},\qquad D(0)=\gamma/b>0 .
\]

\smallskip\noindent\emph{A positive measure for the coefficients.}
For $0<a\le1$ consider $M(s)=\Gamma(1+s)D(as)/D(0)$. Taking logarithms of the
products shows that for $s\ge0$
\[
 \log M(s)=d s+\int_0^\infty(e^{-st}-1+st)\,k_a(t)\frac{\dd t}{t},
 \qquad k_a(t)=\sum_{n\ge1}(e^{-nt}-e^{-\rho_n t/a})
\]
for a real constant $d$. The kernel lies between zero and $(e^t-1)^{-1}$.
Thus $M$ is the moment generating function of a real random variable $Y$
with jumps on the negative half-line, by the L\'evy--Khintchine formula.
In fact its law is self-decomposable. To see this it suffices to show that
$k_a$ decreases. The numbers $d_n=\rho_n/a-n$ increase in $n$, since $a\le1$.
For each $v$ such that $\{n:d_n\ge v\}$ is nonempty let $m(v)$ be its least member.
Then
\[
 k_a(t)=\int_0^{\sup d_n}
 \frac{t\,e^{-(m(v)+v)t}}{1-e^{-t}}\,\dd v .
\]
The integrand is decreasing in $t$ by factoring out $t/(e^t-1)$.
Tilting the law of $Y$ by $e^{pY}$ for $p>0$ replaces $k_a(t)$ by
$e^{-pt}k_a(t)$, so the tilted law remains nondegenerate and self-decomposable.
By Yamazato's theorem it has a unimodal density \cite{Sato,Yamazato}.

\smallskip\noindent\emph{The sign change.}
Put $V=e^Y$ and $J(x)=\sum_{k\ge0}D(ka)(-x)^k=D(0)\E[e^{-xV}]$.
The identity follows from $\E[V^k]=k!D(ka)/D(0)$ and absolute convergence,
including with $x$ replaced by $-x$. Since $g'(t)=(b-t)D(t)$,
\[
 G=(b-a)xJ'(x)-ax^2J''(x).
\]
This proves the strict negative sign for $a\le b$. For $b<a\le1$ set
$\beta=1-b/a$ and $T(s)=e^{\beta s}[-J'(e^s)]$. The sign of $G(a,e^s)$
is the sign of $T'(s)$. Up to a positive factor $T$ is the convolution of
$K(s)=\exp(\beta s-e^s)$ with the density $f$ of $-Y$ under the tilt
$p=1-\beta=b/a$. After normalization, the log-concave kernel $K$ is strongly unimodal by Ibragimov's theorem \cite{Ibragimov}. We need a more precise comparison to control the zeros of the derivative. Choose $m$ so that $f$ is nondecreasing on $(-\infty,m)$ and nonincreasing on $(m,\infty)$. For $s_2>s_1$ we have
\begin{equation}
 T'(s_2)\le \frac{K(s_2-m)}{K(s_1-m)}T'(s_1).                 \label{eq:cross}
\end{equation}
Indeed $K(s_2-t)/K(s_1-t)$ increases in $t$. First replace $f$ by $\min(f,A)$
and write the derivative of the convolution as $K*\dd\min(f,A)$. The signed measure is nonnegative to the left of $m$ and nonpositive to its right. Integrating the
ratio inequality proves the assertion, and boundedness of $K'$ gives
passage to the limit in $L^1$. Since $T$ is real analytic, \eqref{eq:cross}
precludes two zeros of $T'$. Indeed, between any two zeros the inequality gives both $T'\le0$ and $T'\ge0$, so analyticity would give $T'\equiv0$. For $a>b$, however, $G(a,x)>0$ for small $x$.

\smallskip\noindent\emph{The sign at $x=1$.}
For $0<a<1$ the strict inequality $G(a,1)<0$ follows from the symmetric density in the Laplace representation of $E_a(-1)$ \cite[Eq.~(8)]{FS}. In the logarithmic variable $s$ the density is
\[
 \frac{\sin(\pi a)}{2\pi(\cosh(as)+\cos\pi a)}.
\] The absolute value of a variable with this density has distribution function
$P_a(v)=z^{-1}\arctan(\tan z\,\tanh(av/2))$, $z=\pi a/2$. This has
$\partial_aP_a(v)>0$ for $v>0$. Indeed, for fixed $0<c<1$, $\arctan(c\tan z)$
is convex on $(0,\pi/2)$ and vanishes at zero, and $\tanh(av/2)$ increases strictly.
The function $h(v)=(e^{-e^v}+e^{-e^{-v}})/2$ increases strictly, by $\sinh v>v$.
Differentiating $F(a,1)=h(0)+\int_0^\infty h'(v)(1-P_a(v))\dd v$ proves the sign.
The explicit formula yields domination locally in $a$. At $a=1$ the harmonic-number
exponential generating function gives
$G(1,x)=xe^{-x}(1-\gamma-\sum_{n\ge1}x^n/(n(n+1)!))<0$ for $x\ge1$.
At a zero, \eqref{eq:cross} gives $T^\prime\le0$ immediately to its right, hence $G_x\le0$ there. The same argument shows that for each $b<a\le1$ the unique argument
zero of $G(a,\cdot)$ belongs to $(0,1)$.
\end{proof}

\subsection{Transport of order derivatives below order one}
The Mellin transform relates derivatives at $a<1$ to derivatives at $a=1$. We first establish a sign at order one and then transport it with a positive kernel.
\begin{lemma}\label{lem:transport}
For every $x>0$ and $0<a\le1$ one has
\begin{equation}\label{eq:transport}
                 G_a(a,x)+2xG_x(a,x)-3G(a,x)/a>0 .
\end{equation}
\end{lemma}
\begin{proof}
Write $D=t\partial_t$, $U(t)=G(1,t)$ and $V(t)=G_a(1,t)$. At order one the desired inequality reads $Q=V+2DU-3U>0$. We prove it by expanding $e^t Q(t)$. For $s>0$ the beta integral gives
\[
 P_s(t)=e^tE_{1,1+s}(-t)=\frac1{\Gamma(s)}\sum_{n\ge0}\frac{t^n}{n!(n+s)},
 \qquad E_{a,c}(z)=\sum_{k\ge0}z^k/\Gamma(c+ka).
\]
The singularity at $s=0$ is removable. Write $A=\partial_sP_s|_0=\sum u_nt^n/n!$ and $B+2A=\sum v_nt^n/n!$, with $B=\partial_s^2P_s|_0$. Expanding $1/\Gamma(s)$ at zero gives
\begin{align*}
u_0&=\gamma, & v_0&=\gamma^2-\zeta(2)+2\gamma,\\
 u_n&=1/n, & v_n&=d_0/n-2/n^2\quad(n\ge1),
\end{align*}
where $d_0=2+2\gamma$. In the term of index $k$, an order derivative acts as $k\partial_s$. Hence $e^t Q=(D-t)^2(B+2A)-3(D-t)A=\sum_{n\ge1} q_n t^n$, with
\[
 n!q_n=n\{n v_n-(2n-1)v_{n-1}+(n-1)v_{n-2}-3(u_n-u_{n-1})\},\quad v_{-1}=0 .
\]
For $n=1,2,3,4$ respectively the coefficients are
\[
 -\gamma^2+3\gamma+\zeta(2)-3,\quad
 \gamma^2-2\gamma-\zeta(2)+5/2,\quad \gamma/2-1/3,\quad \gamma/18+5/216 .
\]
They exceed $.04,.03,-.05,.05$, respectively. For $n\ge3$,
\[
 n!q_n=\frac{2(d_0-3)}{n-2}+\frac{9-d_0}{n-1}
       +\frac{2}{(n-1)^2}-\frac{4}{(n-2)^2}.
\]
For $n\ge4$, $4/(n-2)^2\le3/(n-1)$ and $3<d_0<4$. Thus $q_n>0$ for $n\ge4$. Since $.03-.05t+.05t^2>0$, grouping the terms of degrees two through four proves $Q(t)>0$ for $t>0$.

\smallskip\noindent\emph{Transfer to smaller orders.}
For $0<a<1$ the even positive kernel
\[
 K_a(y)=\frac{a\sin(\pi a)}{2\pi(\cosh(ay)+\cos(\pi a))}
\]
has bilateral Laplace transform $\sin(\pi s)/\sin(\pi s/a)$ on $|\Re s|<a$ by Euler's beta integral. For $j=1,2$ we claim
\begin{equation}\label{eq:mellin}
 a^{j+1}(\partial_a^jF)(a,t^a)=
 \int_{\R}(\partial_a^jF)(1,te^y)K_a(y)\,\dd y .
\end{equation}
Indeed the Mellin transform in $x$ of $F$ is $\pi/[\sin(\pi s)\Gamma(1-as)]$ for $0<\Re s<1$, by Hankel inversion \cite{GKMR}. Differentiate in $a$ and replace the Mellin variable by $s/a$. The resulting Mellin transform is the order-one transform times $\sin(\pi s)/\sin(\pi s/a)$. Stirling's formula gives exponential decay on vertical lines, so inversion and differentiation in $\log t$ are justified. With $x=t^a$, \eqref{eq:mellin} and the $\log t$ derivative of its first identity give
\[
 a^3(G_a+2xG_x-3G/a)(a,x)=\int_\R Q(te^y)K_a(y)\,\dd y>0.
\]
At $a=1$ the assertion is $Q(x)>0$.
\end{proof}

\subsection{The minimum for small negative arguments}
\begin{proof}[Proof of Theorem~\ref{th:class} for $-1<\lambda<0$]
Fix $x\in(0,1)$. Lemma~\ref{lem:direction} gives $G_x\le0$ at any zero with $a\le1$. Thus \eqref{eq:transport} gives $G_a>0$ there. On $1\le a\le3/2$ the coefficient estimates in Lemma~\ref{lem:mid} give the same conclusion at every zero for $0<x\le1$.
In fact $G>0$ whenever $a\ge7/5$: put $w=-g'$ for $g(t)=1/\Gamma(1+t)$. The ratio of the second to the first coefficient magnitude of $G/x$ is $2w(2a)/w(a)$, and the subsequent ratios decrease by log-concavity. Its logarithmic derivative is at most $(\log w)'(2a)<0$ by the real-zero product in Appendix~\ref{app:order}. At $a=7/5$ the ratio lies in $(.970,.972)$ by the gamma and digamma bounds used there. The alternating series is therefore positive. The strict negative sign for $a\le b$, proved in Section~\ref{sec:phase}, gives existence. Since every zero is an upward crossing there is exactly one, and it is the unique global minimum.

To locate the minimum relative to order one, use the harmonic-number expansion from Lemma~\ref{lem:direction} (see also Apelblat \cite[Eq.~(102)]{Apelblat}). It gives
\[
 G(1,x)=xe^{-x}\left(1-\gamma-\sum_{n\ge1}\frac{x^n}{n(n+1)!}\right).
\]
It is positive for $x<\xi$, zero at $\xi$, and negative for $x>\xi$. The sign pattern just proved places the minimum on the stated side of one. The implicit function theorem makes the minimizing order $m(x)$ real analytic. Since $G_x(1,\xi)<0<G_a(1,\xi)$, implicit differentiation gives $m'(\xi)>0$. This proves the first assertion of Proposition~\ref{prop:loc}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:modulus}]
Fix $a\ge1$. For $0\le t<1$, the alternating series gives
$E_a(-t)\ge 1-t/\Gamma(1+a)>0$.
Indeed, $\Gamma(1+ka)$ increases with the integer $k\ge1$, and $\Gamma(1+a)\ge1$.
For $1<a<2$, Garrappa, Gerhold, Popolizio and Simon \cite[proof of Corollary~7]{GGPS} show that
$|E_a(z)|\ge E_a(\Rea z)$ to the right of the largest negative real zero of $E_a$.
The positivity just proved puts every $s\in(-1,0]$ in this half-plane.
For $a\ge2$ the same comparison holds on the entire plane by \cite[Theorem~1(b)]{GGPS}, and for $a=1$ it is an equality. Taking $y=0$ therefore gives
\[
 \inf_{y\in\R}|E_a(-x+iy)|=E_a(-x),\qquad 0\le x<1 .
\]
For $0<x<1$, Theorem~\ref{th:class} shows that $E_a(-x)$ decreases up to $a=m(x)$ and increases thereafter. Its minimum on $[1,\infty)$ is attained at $1$ for $x\le\xi$ and at $m(x)$ for $x>\xi$. This proves the formula for the infimum and the bound on $[-\xi,0]$, including $s=0$ since $E_a(0)=1$.

For $s=-x<-\xi$, the formula for $G(1,x)$ above gives $G(1,x)<0$. Since $E_1(-x)=e^{-x}>0$, we have $0<E_a(-x)<e^{-x}$ for $a>1$ sufficiently close to $1$. For $s>0$, taking $a=2$ and $y=0$ gives $E_2(s)=\cosh\sqrt{s}<e^s$ by comparison of the power series. Both endpoints of the strip are therefore sharp.
\end{proof}

\section{The first bifurcation}\label{sec:first}
For $x\ge1$ Lemma~\ref{lem:direction} excludes critical orders at or below $1$. The estimates in the appendices separate the minimum at larger orders from the two critical orders that emerge below $3/2$.

\begin{lemma}[Separation of the critical orders]\label{lem:range}
For $1\le x\le10$, every zero of $G(\cdot,x)$ satisfies $G_a>0$. For $10\le x\le25/2$ there is a unique zero above $3/2$, with $G_a>0$, and $G_x>0$ throughout $1\le a\le3/2$.
\end{lemma}
\begin{proof}
Appendices~\ref{app:order} and~\ref{app:arg} prove the crossing assertions, the sign $G(3/2,x)<0$ for $10\le x\le25/2$, and the strict positivity of $G_x$ in~\eqref{eq:fold6}. Since $G$ is positive for large $a$, the negative value at $3/2$ and the upward crossing at each zero above it give uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:class} for $1\le x\le25/2$ and of Proposition~\ref{prop:firstfold}]
For $1\le x\le10$, the opposite endpoint signs and Lemma~\ref{lem:range} give exactly one critical order. For $10\le x\le25/2$, it remains to count the zeros below $3/2$. Set $v=1/a$, $H(v,\log x)=a^2G(a,x)$ and
\[
 M(x)=\max_{2/3\le v\le .74} H(v,\log x).
\]
By~\eqref{eq:fold6}, $M$ increases strictly with $x$. For $12.3\le x\le12.5$, estimates~\eqref{eq:fold7}--\eqref{eq:fold9} give the shape of the profile. It is strictly concave on $[2/3,.74]$, strictly decreasing on $[.74,.79]$, and negative on $[.79,1]$. The sign on the last interval follows from~\eqref{eq:fold9} at $x=12.5$ and from~\eqref{eq:fold6} for smaller $x$. Its left endpoint is negative and its derivative at $.74$ is negative. Consequently a nonnegative maximum is interior and nondegenerate. As $M$ is negative, zero or positive, the profile has respectively no zero, one double zero or two simple zeros.

For a coarse bracket, the series and remainder in Appendix~\ref{app:arg} at $a=1.37$ give $H<-.00053$ and $|H_v|<.019$ at $x=12.3$, and $H>.026$ at $x=12.5$. By \eqref{eq:fold7},
\begin{equation}
 H(v_c,\log x)\ \le\ M(x)\ \le\ H(v_c,\log x)+H_v(v_c,\log x)^2/20
 \qquad(2/3\le v_c\le .74).                                           \label{eq:fold12}
\end{equation}
Hence $M(12.3)<0<M(12.5)$ and its unique zero $x_*$ is the unique transition. Indeed \eqref{eq:fold6} transfers strict negativity at $12.3$ to every $10\le x<12.3$ on $1\le a\le3/2$. On $a\ge3/2$ there is exactly one zero for these parameters, because $G(3/2,x)<0$, every zero crosses upward, and $G>0$ eventually.
At the tangency, $G=G_a=0$, $G_x>0$, and $H_{vv}=a^6G_{aa}<0$. Locally the zero set is an analytic graph $x=X(a)$ with $X'(a_*)=0$ and $X''(a_*)=-G_{aa}/G_x>0$. Inverting its quadratic expansion gives the two branches in Proposition~\ref{prop:firstfold} with
\begin{equation}\label{eq:fold-coeff}
 c_*=\sqrt{\frac{2G_x(a_*,x_*)}{-G_{aa}(a_*,x_*)}}.
\end{equation}
Between the new zeros $G$ is positive, and immediately outside them it is negative. The smaller order is therefore a minimum and the larger a maximum.

For the sharper enclosure in Proposition~\ref{prop:firstfold}, take $v_c=1/1.370635565$. At $x=12.30376122692$ the scalar series of Appendix~\ref{app:arg} gives
$-5.1\cdot10^{-12}<H<-5.0\cdot10^{-12}$ and $|H_v|<1.3\cdot10^{-8}$.
At $x=12.30376122700$ it gives $6.2\cdot10^{-12}<H<6.4\cdot10^{-12}$.
Inequality \eqref{eq:fold12} now gives the two strict signs.

\smallskip\noindent\emph{Comparison of the minima.}
We compare the two minima by subordination. For $b=3/2$ and $0<a<b$, let $S$ be a positive stable random variable with $\mathbb E e^{-sS}=e^{-s^{a/b}}$.
The gamma integral gives $\mathbb E S^{-ak}=\Gamma(1+bk)/\Gamma(1+ak)$, so
\[
 E_a(-x)=\mathbb E\,[E_b(-x S^{-a})].
\]
Exchanging sum and expectation is justified by $E_a(x)<\infty$. Thus a uniform lower bound at order $b$ holds for every smaller order too.
Writing $r=y^{2/3}$, Hankel deformation gives
\[
 E_{3/2}(-y)=\frac43 e^{-r/2}\cos(\sqrt3 r/2)
    -\frac1\pi\int_0^\infty\frac{e^{-rs}s^{1/2}}{1+s^3}\dd s.
\]
The integral with its factor $1/\pi$ is at most
$\min(1/3,1/(2\sqrt\pi\,r^{3/2}))$. Up to $r=\pi/\sqrt3$ the cosine is nonnegative. Beyond that point the damped cosine term is bounded below by
$-(2\sqrt3/3)e^{-5\pi/(6\sqrt3)}$, its first negative minimum.
These bounds give $E_a(-y)>-1/2$ for all $0<a\le3/2$ and all $y>0$.
At order two, $F(2,x)=\cos\sqrt x<-1/2$ throughout $10\le x\le12.5$.
The minimum above $3/2$ is consequently the unique global minimum even after the fold. Since $G(2,x)<0$ in this range by Lemma~\ref{lem:high}, it lies above order two. At $x=25/2$ all three zeros are simple. The implicit function theorem continues them to a neighborhood, and compactness on $[d,A]$ together with the uniform endpoint signs in Section~\ref{sec:phase} excludes further zeros there.

\end{proof}

\subsection{Endpoint values and the range}\label{sec:endpoints}
For every real $\lambda$, $f_\lambda(a)\to1$ as $a\to\infty$. Indeed, for $a\ge2$ the absolute terms of its defining series are dominated by $|\lambda|^k/k!$. At the other endpoint,
\[
 \lim_{a\downarrow0}E_a(\lambda)=
 \begin{cases}
 (1-\lambda)^{-1},&\lambda<1,\\
 +\infty,&\lambda\ge1.
 \end{cases}
\]
For $0\le\lambda<1$, boundedness of $1/\Gamma(1+t)$ on $t\ge0$ gives dominated convergence. For $\lambda\ge1$, finite partial sums give arbitrarily large lower bounds on the lower limit. For $\lambda=-x<0$, use the subordination formula above with $b=1$. The moments of $S^{-a}$ tend to $k!$, so tightness and moment determinacy give convergence in law to a mean-one exponential variable. Its Laplace transform at $x$ is $(1+x)^{-1}$.

For $\lambda>0$, every value of $f_\lambda$ exceeds $1$, so its infimum is $1$ and is unattained. For $-25/2\le\lambda<0$, its supremum is $1$ and is also unattained. In the one-minimum and stationary-inflection cases this follows from the signs in Table~\ref{tab:classification} and the two endpoint limits. In the three-point case, subordination with $b=2$ gives $F(a,x)<1$ for $a<2$, since the positive stable law has a density and $E_2(-y)=\cos\sqrt y$. On $[3/2,\infty)$ the sole interior extremum is the global minimum, so the supremum there is controlled by $F(3/2,x)$ and the limit at infinity. Finally, restricting the signs in Table~\ref{tab:classification} to $(0,1)$ and using the crossing at $-\xi$ proves Corollary~\ref{cor:mono}.

\section{Asymptotic counts for large negative arguments}\label{sec:asym}
Wong and Zhao \cite{WZ} describe the Stokes curves governing the exponential terms in the large-argument expansion of the Mittag--Leffler function. Counting critical orders requires estimates for the derivatives of these terms as the order varies.

Write $y=\sqrt{x}$, $L=2\log y$, and abbreviate $S(L)$ to $S$. The Hankel representation has two contributions near $a=2$, an algebraic term and a conjugate pair of residues. Above $2$ the phase of that pair determines the count. Just below $2$ its amplitude decays until it is comparable with the algebraic term. We estimate these two ranges separately before treating unbounded orders.

\subsection{Hankel representation}
Let $\mathcal H_\theta$ be the Hankel contour with rays of arguments
$\pm\theta$, $\pi/2<\theta<\pi$, joined by a circle of radius 1 on the
right, oriented from the lower ray to the upper one. Use the principal
logarithm of $s$. For positive real $a$ with $a\theta$ away from odd multiples
of $\pi$, shrinking the usual Hankel contour \cite{GKMR} gives
\begin{align}
 F(a,x)&=H(a,x)+\frac1a\sum_{|(2j+1)\pi|<a\theta}
                 \exp\!\left(e^{(L+(2j+1)\pi i)/a}\right),\label{eq:res}\\
 H(a,x)&=\frac{1}{2\pi i}\int_{\mathcal H_\theta}
            \frac{e^s s^{a-1}}{x+s^a}\,\dd s . \nonumber
\end{align}
All poles have modulus $x^{1/a}>1$. On any compact real order interval
with a fixed angular gap, as $x\to\infty$,
\begin{equation}
 H(a,x)=x^{-1}p(a)+O(x^{-2}),\qquad p(a)=1/\Gamma(1-a),                 \label{eq:algebraic}
\end{equation}
also after any fixed number of order differentiations. Indeed, subtract
$s^{a-1}/x$ in the integral. On the rays
$|x+s^a|\ge c(x+|s|^a)$. The remaining powers of $|s|$ and $\log s$
are integrable against the exponential decay. On the unit circle the
denominator is at least $x-1$.

\subsection{The algebraic region and the oscillations above order two}
Choose a small fixed $\delta>0$. For $a\in[0,2-\delta]$, one can take
$(2-\delta)\theta<\pi$, so there are no residues. The function $p'$ has
a unique zero on $[0,2)$, a simple minimum of $p$. In fact $p'<0$ on
$[0,1]$. On $(1,2)$ it equals $\psi(1-a)/\Gamma(1-a)$, and $\psi$ increases
from $-\infty$ to $+\infty$ on $(-1,0)$. By~\eqref{eq:algebraic},
for sufficiently small fixed $\delta$ there is exactly one simple critical order
in $[0,2-\delta]$ at large $x$.

Near $a=2$, choose $\theta=2\pi/3$. The only residues have indices
$2j+1=\pm1$. Define
\[
 z=e^{(L+i\pi)/a}=P+iQ,\quad W=(L+i\pi)z+a,\quad
 M=2e^P|W|/a^3,\quad \Theta=Q+\arg W .
\]
We take a continuous argument near $\pi/a+\arg(L+i\pi)$. Direct differentiation gives
\begin{equation}
                 G=H_a-M\cos\Theta .                                  \label{eq:phase}
\end{equation}
Since $p'(2)=1$, $H_a\ge c/x$ near 2. On $[2-\delta,2]$ we have
$P\le-c(2-a)y$ and $|W|\le C Lx^{1/(2-\delta)}$.
It follows that $G>0$ if $K L/y\le 2-a\le\delta$, for a sufficiently
large fixed $K$.

\smallskip\noindent\emph{Counting the oscillations on $[2,B]$.}
On this interval the principal residue pair dominates the order derivative. Cover $[2,B]$ by finitely many intervals with admissible
ray angles and a uniform gap. Every other pole included in~\eqref{eq:res}
has real part at most $P-c_B x^{1/a}$, since its absolute angle is larger
than $\pi/a$ and at most $\theta<\pi$. Its first two order derivatives
cost at most $C_B(1+L x^{1/a})^2$ as prefactors. Therefore
\[
 G/M=-\cos\Theta+e,\qquad
 \sup_{[2,B]}\big(|e|+|e_a/\Theta_a|\big)=o(1).
\]
For clarity, $M\asymp_B e^P Lx^{1/a}$, $P\ge0$, and
$|(\log M)_a|=O_B(Lx^{1/a})$. Also
\[
 Q_a=-\frac{x^{1/a}}{a^2}\left(L\sin(\pi/a)+\pi\cos(\pi/a)\right),\qquad
 (\arg W)_a=O_B(1).
\]
Thus $-\Theta_a\asymp_B Lx^{1/a}$. These estimates and~\eqref{eq:algebraic}
give the displayed error, including on overlapping contour neighborhoods.
Each complete half-turn in $\Theta$ from $k\pi$ to $(k+1)\pi$ now contains
exactly one simple zero. The signs differ at its ends, and at every zero
$|\sin\Theta|$ is close to one, fixing the crossing direction.
The two possible incomplete half-turns change the count by $O(1)$. Since $Q(2)=\sqrt{x}$, $Q(B)=x^{1/B}\sin(\pi/B)$, and the change in $\arg W$ is bounded, the count is exactly the asymptotic formula~\eqref{eq:upper-count}.

\subsection{The layer just below order two}
Use the coordinate $t=(\pi/4)y(2-a)$, which grows as $a$ decreases.
We need $0\le t\le K_1 L$ with a sufficiently large fixed $K_1$.
Put $u=t-S$ and $h=H_a/M>0$. In this range, uniformly,
\begin{align}
 \log h &= u+\log\frac{L}{\sqrt{L^2+\pi^2}}+O(L^4/y),\label{eq:h}\\
 \Theta &= y+\frac L\pi(S+u)+\frac\pi2+\arctan(\pi/L)+O(L^4/y).\label{eq:T}
\end{align}
The errors retain their order after any fixed number of $u$ derivatives.
For bounded $u$ one $y$ derivative, with $u$ fixed, reduces the error
bound to $O(L^4/y^2)$.

We justify the derivative bounds before using the expansions to count zeros.
For $z_\pm=\exp((L\pm i\pi)/a)$ expand
$1/a=1/2+t/(\pi y)+O(t^2/y^2)$ to get
\[
 z_\pm=\pm i y-t\ \pm iLt/\pi+O(L^4/y).
\]
It follows that $P=-t+O(L^4/y)$ and $Q=y+Lt/\pi+O(L^4/y)$.
Moreover $|W|=y\sqrt{L^2+\pi^2}(1+O(L^2/y))$ and
$\arg W=\pi/2+\arctan(\pi/L)+O(L^2/y)$. Formula~\eqref{eq:algebraic}
gives $H_a=y^{-2}(1+O(L/y))$. Together these imply~\eqref{eq:h}--\eqref{eq:T}.
For Cauchy estimates, extend $P,Q$ by the half sum and the difference
$(z_+-z_-)/(2i)$, and extend $|W|,\arg W$ by
$(W_+W_-)^{1/2}$ and $(\log W_+-\log W_-)/(2i)$ with the indicated branches.
The expansions hold on disks of fixed radius in $u$ and, for bounded $u$,
on $|y-y_0|<c y_0$ for positive $y_0$ large and small absolute $c$.
For the integral $H$ on these disks, the denominator on the rays is
bounded below by $c'(|x|+|s^a|)$. Indeed, when the two magnitudes are comparable,
$\log|s|=O(L)$ and $|\Ima a|=O(L/y_0)$, while $|\arg x|=O(c)$.
The angular gap at $a=2$ therefore persists. Otherwise the triangle
inequality suffices. This also justifies the expansion of $H_a$ in the disks.

\smallskip\noindent\emph{Where the oscillations stop.}
The critical orders satisfy $h=\cos\Theta$.
If $t\le S-1/L$, then $0<h\le1-1/(2L)$ and
$|h_\Theta|=O(1/L)$ by~\eqref{eq:h}--\eqref{eq:T}. At a zero,
$|\sin\Theta|\gg L^{-1/2}$ (in the sense of a constant lower bound times
$L^{-1/2}$). Thus every complete half-turn has exactly one simple
zero. If $t\ge S+1/L$ then $h>1$, and there are no zeros.
In the remaining band $|t-S|\le1/L$ the phase varies by $O(1)$.
Zeros there have $\cos\Theta>1/2$. On each such arc
$(h-\cos\Theta)_{\Theta\Theta}=h_{\Theta\Theta}+\cos\Theta>1/3$,
since $h_{\Theta\Theta}=O(L^{-2})$. Hence there are $O(1)$ zeros
in the band, including any double zero. On $0\le t\le S-1/L$, the phase increases by $LS/\pi+O(1)$, by~\eqref{eq:T}. Division by $\pi$ counts the complete half-turns. The single order below the layer and the two end pieces change the total by $O(1)$, which proves~\eqref{eq:lower-count}.

\subsection{The unbounded range of orders}\label{sec:jensen}
It remains to bound the number of zeros beyond an arbitrarily large fixed order. Fix an integer $m\ge3$ and put $B=m+2$. We shall bound $N_{[B,\infty)}(x)$ by $x^{1/m+o(1)}$ using a disk in the complex order plane.
Put $A=4L/\log L$. The right side of \eqref{eq:tail}
is less than $1/2$ for $a\ge A$ once $x$ is large. At $a=A$ it also gives
$G(A,x)\ge x\psi(1+A)/(2\Gamma(1+A))$, so $-\log|G(A,x)|=O(L)$
in the sense of an upper bound, by Stirling's formula.

Write $a=s+iv$. The gamma product gives, for $s>0$,
\[
 \frac{1}{|\Gamma(1+ka)|}
 \le\frac{\exp(kv^2/(2s))}{\Gamma(1+ks)},\quad k\ge1,
\]
by $\log(1+w)\le w$ and $\sum_{j\ge1}(ks+j)^{-2}\le1/(ks)$.
This proves locally uniform convergence on $\Rea a>0$.
On $|a-A|\le A-m$ one has $s\ge m$ and $v^2\le2A(s-m)$, so
\[
 |F(a,x)|\le\sum_{k\ge0}\frac{(xe^A)^k}{(mk)!}
            \le\exp\big((xe^A)^{1/m}\big).
\]
Cauchy's estimate gives the same bound up to a constant for $|G|$ on
$|a-A|\le A-m-1$. Jensen's formula centered at $A$ thus bounds the zero
count in the smaller disk of radius $A-m-2$ by
\[
 \frac{(xe^A)^{1/m}+O(L)}
 {\log((A-m-1)/(A-m-2))}
 =x^{1/m+o(1)}.
\]
The smaller disk covers $[B,A]$, and $G$ has no real zeros above $A$. Given $\varepsilon>0$, choose $m>1/\varepsilon$. Both the tail just bounded and the term $x^{1/B}$ in~\eqref{eq:upper-count} are $O_\varepsilon(x^\varepsilon)$. The lower-order count~\eqref{eq:lower-count} is $O((\log x)^2)$. Adding the three contributions and counting a shared endpoint only once proves Theorem~\ref{th:count}.

\subsection{Fold locations and the direction of crossing}
We now prove Proposition~\ref{prop:latefold}. All zeros outside $|t-S|\le1/L$ in the fixed interval $(0,B]$ are simple. Inside this band a multiple zero is a tangency between the graphs of $h$ and $\cos\Theta$.
In a fixed neighborhood $|u|\le1$, set
$D=(\log h)_u/\Theta_u$.
There $D=\pi/L+O(L^4/y)$ with the derivative bounds inherited from
\eqref{eq:h}--\eqref{eq:T}. A tangency is characterized exactly by
\[
 V:=\log h+\tfrac12\log(1+D^2)=0,\qquad
 \Theta+\arctan D\in2\pi\mathbb Z .
\]
Indeed its two equations are $\cos\Theta=h$ and $\sin\Theta=-hD$.
The $L$-dependent logarithms cancel in $V$, so
$V=u+O(L^4/y)$, $V_u=1+O(L^4/y)$, and $V_y=O(L^4/y^2)$.
Thus there is precisely one candidate $u_c(y)=O(L^4/y)$,
with $u_c'(y)=O(L^4/y^2)$. The remaining phase along this curve is
\[
 \Xi(y)=y+\frac{LS}{\pi}+\frac\pi2+2\arctan(\pi/L)+O(L^5/y).
\]
Its derivative is $1+O(L/y)>0$ by the differentiated expansions.
Therefore $\Xi(y_n)=2\pi n$ has exactly one solution for every sufficiently
large $n$. Since $y_n=2\pi n+O((\log n)^2)$, replacing $L_n$ by $\ell_n$
in $L_n S(L_n)$ costs $o(1)$. Substitution in the phase equation and in $a=2-4(S+u)/(\pi y)$ gives the two locations in Proposition~\ref{prop:latefold}.

Finally use $(\Theta,y)$ as coordinates near the tangency. At fixed phase,
\[
 (\partial_y\log h)_\Theta=(\partial_y\log h)_u-D(\partial_y\Theta)_u
                        =-\frac{\pi}{L}(1+o(1)).
\]
Also $(h-\cos\Theta)_{\Theta\Theta}=1+o(1)$ there.
Thus a strict local minimum of $h-\cos\Theta$ crosses down through zero
as $y$ increases. Because $G=M(h-\cos\Theta)$ with $M>0$, two simple zeros
are born, with $G$ positive outside the pair and negative inside. This
gives a maximum followed by a minimum in increasing order $a$.

Further folds whose orders tend to infinity with $x$ remain an open possibility.

\appendix
\section{Uniform estimates in the order variable}\label{app:order}
Here $g(t)=1/\Gamma(1+t)$ and $\psi(1+b)=0$. To isolate the original minimum it suffices to show that every zero above $3/2$ crosses upward. We first prove this on $[8/5,\infty)$, where coefficient ratios are particularly effective. We then cover the remaining strip and obtain the small-argument estimates needed in Section~\ref{sec:unit}.

\subsection{Upward crossings for orders at least eight fifths}
\begin{lemma}\label{lem:high}
Let $1\le x\le25/2$. At every zero with $a\ge8/5$, $G_a>0$. The levels $a=8/5$ and $a=2$ are crossed precisely at the parameters in Proposition~\ref{prop:loc}. For $8\le x\le25/2$, $G<0$ throughout $8/5\le a\le2$.
\end{lemma}
\begin{proof}
On $t>b$ set $w(t)=-g'(t)>0$ and $u(t)=-(\log w)'(t)$.
By the product for $(t-b)D(t)=w(t)$,
$u'(t)=(t-b)^{-2}+\sum_{n\ge1}(t+\rho_n)^{-2}>0$ and $u''<0$.
Thus $\log w$ is concave and $u$ is increasing and concave.
Its zero $r$ satisfies $1.45<r<1.5$. Indeed
$g''/g=\psi^2-\psi'$ (arguments $1+t$). At $5/2$ the digamma and trigamma
values lie in $(0.703,0.704)$ and $(0.490,0.491)$, and
$\psi(2.45)<0.704-0.05(0.490)$. The same expression for $g''$ is negative
for $0\le t\le b$, since $|\psi|\le\gamma$ and $\psi'(1+t)>1/(1+t)$ there.
Write $v_k=k w(ka)$, $p_k=k u(ka)$ and $B_k=v_k(p_k-p_1)$. Then
\[
 G=\sum_{k\ge1}(-1)^{k+1}v_kx^k,\qquad
 G_a+p_1G=\sum_{k\ge2}(-1)^k B_kx^k.
\]
For $a\ge r$ the sequence $B_k$ is positive and log-concave from $k=2$
onwards. It is proportional to the values at $t=ka$ of
$t^2w(t)[u(t)-au(a)/t]$. The bracket vanishes at $a$ and is positive,
increasing and concave on $t>a$, hence log-concave there. The $v_k$
are log-concave as well. With $z=xv_3/v_2$, the first ratio for the sum
with the $B_k$ is
\begin{equation}
 z\,\frac{3u(3a)-u(a)}{2u(2a)-u(a)}
 \ \le\ z\left(3-\frac{u(a)}{2u(2a)-u(a)}\right)                 \label{eq:high2}
\end{equation}
by concavity. Every ratio $v_{k+1}/v_k$ decreases in $a$ whenever
$(k+1)a>r$ and $ka>b$, since $(\log w)'$ decreases and
$(\log w)'((k+1)a)<0$.

\smallskip\noindent\emph{Orders at least two.}
Suppose $1\le x\le25/2$. For $a\ge5/2$, $z<0.20$ by $v_3/v_2<0.016$ at
$5/2$. Thus $G_a+p_1G>0$. On $2\le a\le5/2$ we have $u(a)>0.49$ and
$u(2a)<1.61$. If $z\le0.35$, \eqref{eq:high2} is less than $0.35(3-0.49/(3.22-0.49))<1$,
so again $G_a+p_1G>0$.

It remains to consider $0.35<z<0.78$, where the upper bound follows from
$v_3/v_2<0.0624$ at $a=2$. Define $C=v_1v_3/v_2^2$, $D_3=v_2v_4/v_3^2$.
Uniformly on $[2,5/2]$,
\[
 C<0.236,\qquad D_3>0.36,\qquad x v_5/v_4<0.20.
\]
For the last bound use $v_5/v_4<0.016$ at 2.
For the first two bounds, the symmetric ratio
$w((j-1)a)w((j+1)a)/w(ja)^2$ is
\[
 P_j(a)\prod_{n\ge1}\left(1-\frac1{(j+\rho_n/a)^2}\right),
 \qquad P_j(a)=1-(j-b/a)^{-2}.
\]
Only $P_j$ increases with $a$. Thus $C\le C(2)P_2(5/2)/P_2(2)$
and $D_3\ge D_3(5/2)P_3(2)/P_3(5/2)$.
Use $C(2)<0.229$, $D_3(5/2)>0.372$, and $0.46<b<0.47$.
These endpoint inequalities use only integer and half-integer gamma and digamma values.
The alternating tail and log-concavity of $v_k$ now give
\[
 \frac{G}{x^2v_2}\le C/z-1+z-D_3z^2(1-xv_5/v_4)
   <0.236/z-1+z-0.288 z^2<0 .
\]
The last expression is convex on $[0.35,0.78]$ and negative at both ends.
Thus every zero with $a\ge2$ has $G_a>0$.

At $a=2$, $G(2,x)/x$ decreases strictly up to $25/2$.
Its derivative is bounded above by
$-v_2+2v_3 x-3v_4 x^2+4v_5 x^3$, since the remaining alternating
terms decrease in magnitude ($xv_5/v_4<0.20$ and the ratios $v_{k+1}/v_k$
decrease). This cubic is increasing since $(6v_4)^2<96v_3v_5$.
Its endpoint value at $25/2$ is negative. These checks, and the
opposite signs of $G(2,5)$ and $G(2,6)$, use $v_k=k(H_{2k}-\gamma)/(2k)!$. For the two signs, the partial sum through $k=4$ is a positive lower bound at 5
and the sum through $k=5$ is a negative upper bound at 6.
Positivity for large $a$ and the upward crossing at each zero prove the assertion at order two.

\smallskip\noindent\emph{The interval from $8/5$ to $2$.}
Keep $z$, $C$ and $D_3$ and let $f=(v_2/v_3)(v_5/v_4)$. The product comparison with the factors $P_j$ gives
\[
 C<0.281,\qquad 0.42<D_3<0.50,\qquad f<0.32 .
\]
Indeed, at $a=8/5$ the three adjacent symmetric ratios
$v_{j-1}v_{j+1}/v_j^2$, $j=2,3,4$, are below $0.269,0.496,0.618$. At $a=2$ the middle ratio exceeds $0.437$. For upper bounds multiply by
$P_j(2)/P_j(8/5)$, and for the lower bound use its reciprocal. The product of the last two ratios is $f$.

Set $T_k=p_k-p_1$. Uniformly on this interval
$T_3/T_2<2.42$, $T_4/T_3\ge4/3$, and $T_5/T_4\le5/3$.
The last two inequalities follow from $u(a)\ge0$, monotonicity
of $u$, and $u(5a)\le(4u(4a)-u(a))/3$ by concavity.
For the first one, put $d=u(3a)-u(2a)$ and $h(t)=\psi'(1+t)/\psi(1+t)$.
Then
\[
 T_3/T_2=1.5+\frac{3d+u(a)/2}{2u(2a)-u(a)},\qquad
 d\le\log(3/2)+h(2a)-h(3a).
\]
Here $h$ decreases, and the digamma difference is bounded by integrating
$\psi'(1+t)\le1/t$. For $a\in[1.6,1.8]$ use
$d<0.406+0.205-0.095$, $u(a)<0.332$, $u(2a)>1.106$.
For $a\in[1.8,2]$ use $d<0.406+0.172-0.081$, $u(a)<0.50$, $u(2a)>1.24$.

If $z\le1/2$, the four terms $k=2,3,4,5$ give a lower bound on
$(G_a+p_1G)/(x^2B_2)$ by log-concavity of $B_k$, since
$xB_5/B_4=z f T_5/T_4<1$. Their sum is
\[
 1-z(T_3/T_2)\left[1-zD_3(T_4/T_3)
                       (1-zfT_5/T_4)\right],
\]
To check positivity it suffices to consider a positive bracket. The quantity subtracted is at most
$2.42z[1-0.56z(1-0.32(5/3)z)]$. This cubic increases on $[0,1/2]$ and is
less than $0.97$ at $1/2$.

If $1/2\le z\le1$, the five-term upper bound on $G/(x^2v_2)$ obtained above
is at most $0.281/z-1+z-0.42z^2(1-0.32z)<0$.
Indeed the expression is convex on $[1/2,1]$ and negative at both ends.
The tail has the required sign since $xv_4/v_3=zD_3<1$.
For $z>1$ and $x\le8$, monotonicity of $v_3/v_2$ gives
$a<7/4$ and $x>5.7$, using $v_3/v_2<0.12$ at $7/4$ and
$v_3/v_2<0.175$ at $8/5$. The residue estimate in the following calculation gives
$G<0$ on this remaining rectangle and also for $8\le x\le25/2$.
Thus every zero at $a\ge8/5$ is an upward crossing in the order variable.

At $a=8/5$, $G/x$ strictly decreases for $z\le1/2$, since its derivative starts
$-v_2+2xv_3\le0$, and the alternating tail starting with $-3x^2v_4$ is negative
by $xfv_3/v_2=zf<0.16$ and decreasing coefficient ratios.
At $x=2$ the partial sum through $k=4$ gives a positive lower bound on $G/x$
(exceeding $0.04$). At $x=3$ we have $z>1/2$, and the preceding inequalities give
$G<0$ throughout $z\ge1/2$. Positivity for large $a$ and simplicity now prove
the assertion about $x_{8/5}$.

\smallskip\noindent\textit{The residue estimate.}
For $8/5\le a\le2$, Hankel deformation onto the negative ray gives
\[
 F=\frac2a e^{r_x\cos\theta}\cos Q+H,\quad r_x=x^{1/a},\quad
 \theta=\pi/a,\quad Q=r_x\sin\theta,
\]
\[ H=\frac1{\pi x}\int_0^\infty e^{-t}t^{a-1}
      \Im\frac{e^{i\pi a}}{1+(t^a/x)e^{i\pi a}}\,\dd t .
\]
The expression and its derivatives extend across $a=2$.
Here $\cos(\pi a)\ge0$, hence $|\partial_a H|\le
[\Gamma(a)+(\Gamma'(a)+2/a^2)/\pi]/x<1.39/x$,
using $\Gamma(a)\le1$ and $\psi(a)\le1-\gamma$.
Write $L=\log x$ and $\phi=\arctan(\pi/L)$. The order derivative of the
residue term is at most
\[
 -\frac{2e^{r_x\cos\theta}}{a^3}
     \big[r_x\sqrt{L^2+\pi^2}\cos(Q+\theta+\phi)-a\big].
\]
For $8\le x\le12.5$ the angle lies between 5.29 and 7.43, so its cosine
exceeds 0.39. In fact $Q$ increases in $x$ and decreases in $a$ because
$L\sin\theta+\pi\cos\theta>0$. The lower and upper bounds on the angle
thus follow by adding the separate endpoint bounds on $Q,\theta,\phi$.
For $(l,h)=(8/5,7/4)$ and $(7/4,2)$ the positive quantity subtracted is
at least
\[
 \frac{2\exp(12.5^{1/l}\cos(\pi/l))}{h^3}
   \big[0.39\,8^{1/h}\sqrt{(\log 8)^2+\pi^2}-h\big].
\]
The two bounds exceed $0.178$ and $0.209$ respectively, each greater than
$1.39/8$. For the additional rectangle $1.6\le a\le1.75$, $5.7\le x\le8$,
$Q$ again increases in $x$ and decreases in $a$.
Using the separate bounds on $Q,\theta,\phi$ gives $5.4<Q+\theta+\phi<6.43$,
so its cosine exceeds $0.60$. The corresponding residue lower bound, with
$8,5.7,0.60$ in place of $12.5,8,0.39$ in the last display
(and $l=1.6,h=1.75$), exceeds $0.37>1.39/5.7$.
The two level-crossing assertions of Proposition~\ref{prop:loc} follow.
\end{proof}

\subsection{Upward crossings near order one}
\begin{lemma}\label{lem:mid}
Every zero of $G$ is an upward crossing with $G_a>0$ in both regions below.
\[
 1\le a\le3/2,\quad 0<x\le2,
 \qquad\qquad a\ge3/2,\quad 1\le x\le25/2.
\]
Also $G(3/2,x)<0$ for $4.5\le x\le25/2$.
\end{lemma}
\begin{proof}
Use $g(t)=1/\Gamma(1+t)$, $w=-g'$, and $u=-(\log w)'$ for $t>b$, where $b$ is the positive root of $\psi(1+b)=0$, $0.461<b<0.462$. Let
\[
 v_k=k w(ka),\quad r_k=v_{k+1}/v_k,\quad T_k=k u(ka)-u(a),\quad B_k=v_k T_k,\quad z=x r_2.
\]
For $a\ge1$ one has
\begin{equation}
 G=\sum_{k\ge1}(-1)^{k+1}x^k v_k,\qquad G_a+u(a)G=\sum_{k\ge2}(-1)^kx^k B_k.\label{eq:strip3}
\end{equation}
Two properties of the coefficients allow uniform comparisons.

\smallskip\noindent\emph{Log-concavity in the index.}
The sequence $v_k$ is log-concave. We show that $B_k$ is positive and log-concave for $k\ge2$, also when $1\le a\le3/2$.
Recall from the real-zero product of $g'$ in Lemma~\ref{lem:direction} that
\[
 u'(t)=(t-b)^{-2}+\sum_{n\ge1}(t+\rho_n)^{-2},
 \qquad n+1/2<\rho_n<n+1.
\]
Indeed $\rho_n=n+\delta_n$, where $\delta_n$ increases and
$\delta_1>1/2$ follows from $\psi(-1/2)=2-\gamma-2\log2>0$.
In particular $u$ increases and is concave. The $B_k$ are samples, up to a positive factor,
of $t^2w(t)[u(t)-au(a)/t]$ at $t=ka$.
If $u(a)\ge0$, the bracket is positive, increasing and concave for $t>a$.
If $u(a)<0$, then $a<1.5$ and $|au(a)|<1.11$, since $u(1)>-1.11$ and
$(au(a))'\ge u(1)+a/(a-b)^2>0$ on $[1,1.5]$.
For $t\ge2$, $t^2u'(t)>1+(t/(t+2))^2>1.11$ and
$-t^3u''(t)/2>1+(t/(t+2))^3>1.11$.
Since $u(2)>0$, the bracket is again positive, increasing and concave on $[2a,\infty)$. This proves the assertion.

\smallskip\noindent\emph{Monotonicity of the ratios in the order.}
Set $D_j=r_j/r_{j-1}$. On $a\ge1$ each $D_j$ with $2\le j\le6$ decreases, as does $r_2$.
Indeed the symmetric product for $D_j$ is a constant times the product of $1-(j+c/a)^{-2}$ over $c=-b,\rho_1,\rho_2,\ldots$.
Its logarithmic derivative multiplied by $a^2$ is
\[
 -2\sum_c\frac{c}{(j+c/a)((j+c/a)^2-1)}.
\]
Each summand decreases with $a$ with the sign as displayed, so it suffices to check the derivative at $a=1$.
At that point it equals $2ju(j)-(j-1)u(j-1)-(j+1)u(j+1)$ and is less than
$-0.008,-0.24,-0.21,-0.18,-0.15$ for $j=2,3,4,5,6$.
These are integer gamma evaluations, with $u(t)=\psi(1+t)-\psi'(1+t)/\psi(1+t)$.
Also $(\log r_2)'=2u(2a)-3u(3a)<0$.
In particular $C=D_2$, $D=D_3$, $f=r_4/r_2$, $g_5=r_5/r_2$ and $h_6=r_6/r_2$ are decreasing (the last three are products of successive $D_j$).

For $1\le a\le1.6$ one has
\begin{equation}
 T_3/T_2<2.31,\qquad T_4/T_3>1.24,\qquad T_5/T_4<1.56.\label{eq:strip4}
\end{equation}
For the first, put $d=u(3a)-u(2a)$. Integrate the formula for $u'$ and compare the sum with the integral over the consecutive unit intervals whose midpoints are $n+1/2$, using convexity, to obtain
\[
 d\le \frac a{(2a-b)(3a-b)}+\log\frac{3a+1}{2a+1},\qquad
 T_3/T_2=1.5+\frac{3d+u(a)/2}{2u(2a)-u(a)}.
\]
At consecutive endpoints $A,B$ from $1,9/8,5/4,11/8,3/2,8/5$, use $A$ for the first term in the bound on $d$, $B$ for the logarithm and for $u(a)$, and $u(2A)$ in the denominator. These yield upper bounds $2.281,2.291,2.292,2.289,2.263$, respectively.
For $T_4/T_3$ use $1+u(3a)/(3u(3a)-u(a))$ as a lower bound and $u(3)>1.03$.
For the last ratio use
$1.25+[5(u(5a)-u(4a))+u(a)/4]/T_4$ and the same integral estimate
$u(5a)-u(4a)<0.064+\log(5/4)$, with $u(4)>1.35$ and $u(1.6)<0.13$.

If $z\le0.54$, retain the first four terms on the right of the second equation of \eqref{eq:strip3}.
They are a lower bound by log-concavity, since $x B_5/B_4=z fT_5/T_4<1$.
Dividing by $x^2 B_2$ gives
\[
 1-z(T_3/T_2)[1-zD(T_4/T_3)(1-z f T_5/T_4)]>0.
\]
Indeed $D\ge D(1.6)>0.495$, $f\le f(1)<0.417$, and
$2.31 z[1-0.495(1.24)z(1-0.417(1.56)z)]$ increases up to $0.54$, where it is less than $0.980$. Thus $G_a>0$ at every zero in this range of $z$.

Now let $x\le2$, $1\le a\le3/2$, $z\ge0.54$. Truncate the first equation of \eqref{eq:strip3} after $k=7$,
an upper bound since the remaining terms decrease in magnitude (in particular $z h_6<1$).
On each interval $[A,B]$ in the table,
\[
 \frac G{x^2v_2}\le U(z)=C_0/z-1+z-D_0z^2[1-f_0z+e_0z^2(1-h_0z)].
\]
Here $C_0,f_0,h_0$ bound $C,f,h_6$ from above at $A$, $D_0,e_0$ bound $D,fg_5$ from below at $B$, and $Z\ge 2r_2(A)$.
The square bracket stays positive since $f_0Z<1$ and $h_0 Z<1$.
\[
\begin{array}{ccccccccc}\toprule
 {[A,B]}& C_0&D_0&f_0&e_0&h_0&Z& U(0.54)<& U(Z)<\\\midrule
 {[1,9/8]}&.312&.568&.417&.1155&.264&1.362&-.015&-.008\\
 {[9/8,5/4]}&.309&.549&.393&.0998&.239&1.042&-.017&-.061\\
 {[5/4,3/2]}&.301&.510&.369&.0734&.215&.790&-.024&-.066\\\bottomrule
\end{array}
\]
These rational comparisons use only the endpoint formula $v_k=k\psi(1+ka)/\Gamma(1+ka)$.
For reproducible scalar bounds anywhere in the coefficient estimates one may shift the gamma and polygamma arguments by 12 using the recurrence and use Stirling's formula through $B_8$ with the first omitted term bounding the remainder, including the differentiated formulas on the positive axis.
To check convexity, set $k_0=1-3 e_0/(10 f_0 h_0)$. Then
\[
 U''\ge 2C_0/z^3-2D_0+6D_0 f_0 k_0z
 \ge 8 C_0^{1/4}(D_0f_0 k_0)^{3/4}-2D_0>0.30 .
\]
The first inequality uses $2z(1-5h_0z/3)\le3/(10h_0)$.
Thus $G<0$ throughout the three indicated cases.

\smallskip\noindent\textit{Extension above three halves.}
It remains to justify simplicity for $3/2\le a\le8/5$ up to $x=25/2$.
For $z\le0.54$ use \eqref{eq:strip3}--\eqref{eq:strip4}. For $0.54\le z\le1$ the upper sum through $k=5$ yields
\[
 G/(x^2v_2)\le 0.279/z-1+z-0.495z^2(1-0.324z)<0.
\]
Negativity follows from convexity and the endpoint bounds $C(1.5)<0.279$, $D(1.6)>0.495$, and $f(1.5)<0.324$.
For $z>1$, $x>4.5$ since $r_2(1.5)<0.221$. We prove $G<0$ for $4.5\le x\le12.5$ on the entire order strip.

Write $F=R+H$ for the residue and cut contributions in the Hankel representation used in Lemma~\ref{lem:high}. Put $r=x^{1/a}$, $\theta=\pi/a$, $Q=r\sin\theta$, $S=Q+\theta+\arctan(\pi/\log x)$, and $L=(\log^2 x+\pi^2)^{1/2}$.
Then $-R_a\ge B_0(\cos S-a|\cos Q|/(rL))$ with $B_0=2rL e^{r\cos\theta}/a^3$.
In the following table, the first two ranges in each row bound $x$ and $a$. The middle columns enclose $Q$, and the last gives a lower bound on $-R_a$.
\[
\begin{array}{ccccc}\toprule
 x&a&Q_{\min}\ge&Q_{\max}\le&-R_a>\\\midrule
 {[4.5,8]}&[1.5,1.6]&2.36&3.70&0.35\\
 {[8,10.5]}&[1.5,1.6]&3.38&4.153&0.37\\
 {[10.5,12.5]}&[1.5,1.55]&4.09&4.665&0.088\\
 {[10.5,12.5]}&[1.55,1.6]&4.01&4.581&0.19\\\bottomrule
\end{array}
\]
Here $Q$ increases with $x$. For fixed $x$ it is concave in $\theta$, since $\log(x)/\pi<1$ and $\cos\theta<0$, so its minimum occurs at an endpoint. For $x\ge8$ it increases in $\theta$, since $\log x>-\pi\cot\theta$. For the first upper bound simply use $8^{2/3}\sin(\pi/1.6)<3.70$.
To verify the last column for $x\in[l,h]$, $a\in[c,d]$, put $v=h^{1/c}$. Then
$B_0\ge 2v e^{-v/2}\sqrt{\log^2l+\pi^2}/d^3$ because $r>2$. Bound $S$ by adding the separate endpoints for $Q,\theta,\arctan(\pi/\log x)$ and use $r\ge l^{1/d}$. In the last two rows also use $|\cos Q|\le|\cos Q_{\min}|$.

Since $\cos(\pi a)\ge0$, the cut term obeys $|H_a|<1.42/x$, using $|1+z|\ge1$, $\Gamma(a)\le1$ and $\Gamma'(a)\le1-\gamma$ in the formula for $H_a$ above (equivalently $|H_a|\le[\Gamma(a)+(\Gamma'(a)+2/a^2)/\pi]/x$).
This suffices except in row three. There put $c=\cos(\pi a)$, $s_1=\sin(\pi a)$, $y=t^a/x$ and $D=1+2cy+y^2$. The two terms of $xH_a$ under the weight $e^{-t}t^{a-1}\dd t$ are
\[
 [c(1+y^2)+2y]/D^2,\qquad (s_1/\pi)(1-y^2)\log t/D^2.
\]
The first integrates to at most $0.157\Gamma(a)+2\Gamma(2a)/x$. The second is at most
$[1/a^2+\int_{4.5}^\infty t^2e^{-t}\dd t]/\pi$,
since $x^{1/a}>4.5$ and only $t<1$ or $t>x^{1/a}$ can contribute positively.
Using $\Gamma(2a)\le\Gamma(3.1)<2.25$ gives $H_a<0.081$.
Thus $G=R_a+H_a<0$ in all rows. Together with Lemma~\ref{lem:high}, this proves the assertion about $a\ge3/2$.

For $0<x\le2$ and $1\le a\le3/2$, \eqref{eq:strip3} and the three upper polynomials now give $G_a>0$ at every zero in this strip.\end{proof}

\section{Uniform estimates near the first fold}\label{app:arg}
It remains to control $G$ on $1\le a\le3/2$. We use the profile at order one in two ways. In the complex argument plane, harmonic bounds first exclude zeros on part of the strip and give $G_x>0$ near the bifurcation. In the reciprocal order $v=1/a$, interpolation then proves strict concavity at the tangency. Throughout both appendices, decimals in inequalities denote terminating rationals. We use the gamma-function estimates in \cite[Ch.~5]{DLMF}.

\subsection{Recovering the strip from the profile at order one}
Set $g(t)=G(1,t)$ and $h(t)=t g'(t)$. With $H_k=\sum_{j=1}^k1/j$,
\begin{equation}
 g(z)=\sum_{k\ge1}\frac{(-1)^{k+1}k(H_k-\gamma)z^k}{k!},\qquad
 z g'(z)=(1-z)g(z)-1+(1+z)e^{-z}.                              \label{eq:fold1}
\end{equation}
For $1<a\le3/2$, put $A=\pi/a$, $D=\pi-A$, $B=2A-\pi$, $t=x^{1/a}$ and $z=t e^{iD}$. The nonnegative kernel
\[
 K(y)=\frac{\sin(\pi B/A)}{2A[\cosh(\pi y/A)+\cos(\pi B/A)]}
\]
has bilateral Laplace transform $\sin(Bs)/\sin(As)$ for $|\Re s|<a$, with value $B/A=2-a$ at zero.
This follows by substituting $u=e^{\pi y/A}$, decomposing $1/(u^2+2u\cos(\pi B/A)+1)$ into simple fractions and using Euler's beta integral.

\begin{lemma}
The order derivative and its argument derivative are recovered from $g$ and $h$ by
\begin{align*}
 a^2G(a,x)&=2\Rea g(z)-\int_{\mathbb R}g(te^y)K(y)\dd y,\\
 a^3xG_x(a,x)&=2\Rea h(z)-\int_{\mathbb R}h(te^y)K(y)\dd y .
\end{align*}
\end{lemma}
\begin{proof}
For $1<a<2$ and $0<\Re s<1$, Hankel inversion gives the Mellin transform $\pi/[\sin(\pi s)\Gamma(1-as)]$ of $F(a,\cdot)$. Differentiate in $a$ and change the Mellin variable to $as$. The transform of $a^2G(a,t^a)$ with respect to $t$, divided by that of $g(t)$, is $\sin(\pi s)/\sin(As)$ (the equality of products applies also at zeros). The identity
\[
 \frac{\sin(\pi s)}{\sin(As)}=2\cos(Ds)-\frac{\sin(Bs)}{\sin(As)}
\]
gives the first formula. Rotating the two rays for $g$ is justified by $g(z)=O(1/|z|)$ on $|\arg z|\le\pi/3$. Indeed \eqref{eq:fold1}, or termwise integration, gives
\begin{equation}
 g(z)=(1-\gamma)ze^{-z}-z^2\int_0^1(-t-\log(1-t))e^{-tz}\dd t.              \label{eq:fold2}
\end{equation}
The weight is $O(t^2)$ at zero. Differentiating with respect to $\log t$ gives the second identity. All Mellin differentiations on a compact real order interval below $2$ are dominated by exponential decay on vertical lines.
\end{proof}

On the positive axis,
\begin{equation}
 g(t)>-\frac{3}{4\sqrt t},\qquad h(t)<\frac{0.78}{\sqrt t}.                 \label{eq:fold3}
\end{equation}
Here are details of these scalar bounds. For $y=g+C t^{-p}$,
$(e^t y/t)'=e^t S_p(t)/t^2$ with $S_p=C(t-1-p)t^{-p}-1+(1+t)e^{-t}$.
For $p=0$, $C=3/8$, $S_0$ is strictly increasing and its zero belongs to $(3.2,3.3)$. At $3.2$ one has $g>-.372$ and $S_0>-.005$. Thus the minimum of $e^ty/t$ is positive: its possible decrease from the value at $3.2$ is below $.1\,e^{3.3}(.005)/(3.2)^2$. This gives $g>-3/8$. It implies the first inequality in \eqref{eq:fold3} up to 4. Beyond 4 use $p=1/2,C=3/4$: $S_{1/2}(4)>0$ and $S_{1/2}'>0$ there and thereafter, since $t^{5/2}e^{-t}/(t+1.5)$ decreases for $t\ge4$.

For $0<t\le1$, \eqref{eq:fold2} gives $g\le(1-\gamma)te^{-t}$ and \eqref{eq:fold1} then gives $h<0.2$.
On $1\le t\le3$ use $h\le (3/8)(t-1)-1+(1+t)e^{-t}<0$. For $t>1$ let $Y=h-C t^{-1/2}$, $C=.78$, $\mu=e^t/[t(t-1)]$. By \eqref{eq:fold1},
\[
 (\mu Y)'=\frac{\mu T(t)}{\sqrt t(t-1)},\qquad
 T=C(3.5-t-1.5/t)+\sqrt t[1-(1+t^2)e^{-t}].
\]
To verify $T>0$ on $[3,5]$, on $[3,4],[4,4.5],[4.5,5]$ bound the decreasing summand at the right and the increasing summand at the left.
For $t\ge5$, $T'<0$ since
$T'\le C(-1+1.5/25)+1/(2\sqrt5)+16\sqrt5 e^{-5}<0$.
Its zero is between $6.1$ and $6.2$. At $6.1$, $h<.291$ and $0<T<.04$, so $\mu Y$ stays negative even at its maximum: its increase from $6.1$ is at most $.1\sup_{[6.1,6.2]}\mu\, .04/(\sqrt{6.1}\,5.1)$. The point values here follow from \eqref{eq:fold1}.

Since $\int e^{-y/2}K(y)\dd y=\cos D/\cos(D/2)\le\cos(D/2)$, \eqref{eq:fold3} yields two harmonic comparisons. Put
\[
 W_1(z)=g(z)+\tfrac38 z^{-1/2},\qquad W_2(z)=-h(z)+0.39 z^{-1/2},
\]
using the principal square root. Then
\begin{equation}
 a^2G(a,x)\le2\Rea W_1(z),\qquad a^3xG_x(a,x)\ge-2\Rea W_2(z).             \label{eq:fold4}
\end{equation}
These inequalities extend to $a=1$ by continuity.

\subsection{Two harmonic bounds}
The maximum principle reduces the two sign estimates in~\eqref{eq:fold4} to estimates on the edges of two polygons. Write $(u,v)=(\Rea z,\Im z)$ in this section. Let $P_1$ and $P_2$ have respectively the following vertices in cyclic order:
\[
\begin{split}
P_1:\;&(10,0),(285/32,25/16),(597/100,88/25),(97/28,1161/280),\\
      &(76/33,133/33),(1,7/4),(17/10,6/5),(2,0);\\
P_2:\;&(25/2,0),(1733/170,49/17),(269/55,1376/275),\\
      &(427/160,2989/640),(9/4,63/16),(10,0).
\end{split}
\]
We prove $\Rea W_j<0$ on $P_j$ by bounding each edge with one-variable Hermite interpolation. First we identify the part of the order strip covered by each polygon.

The image of $10\le x\le 12.5$, $1\le a\le1.5$ is in $P_2$. The outer sides of $P_2$ are the upper bounds on $u+.8v$, $u+2.5v$, and $v-.15u$, with respective thresholds $12.5,17.4,4.27$.
For $P_1$, the four corresponding linear forms $u+.7v$, $2u+3v$, $u+4v$, $v-.1u$ have thresholds $10,22.5,20.05,3.8$ at $x\le10$.
Indeed for any upper endpoint $X$, put $k=\log X/\pi$. On the outer spiral, $pu+qv=Xe^{-kD}(p\cos D+q\sin D)$, with maximum at $\arg(p+iq)-\arctan k$ clipped to $[0,\pi/3]$. The other radii satisfy the same upper bounds by scaling. On the inner spiral $X=10$, the minimum of $63u+124v$ occurs at an endpoint and is at least $630$. The common angular enclosure is $0\le v\le7u/4$. This proves the claim for $P_2$ and proves that for $2\le x\le10$ the only points missed by $P_1$ are at smaller radii than its inner broken line joining $(2,0)$ to $(17/10,6/5)$ to $(1,7/4)$.

\paragraph{Verification on the edges.} The following details use only polynomial identities and elementary series with analytic tail bounds. For a segment from $w$ to $q$, write $d=q-w$. For $f(t)=\Rea W(w+td)$ use its degree-seven Hermite polynomial matching derivatives through order three at 0 and 1. Its largest Bernstein coefficient is the largest of
\begin{equation}
 \sum_{k=0}^l\frac{\binom lk}{\binom7k k!}\Rea[W^{(k)}(p)b^k],\quad
 l=0,1,2,3,\quad (p,b)=(w,d),(q,-d).                                 \label{eq:fold5}
\end{equation}
The interpolation error is at most $|d|^8\max|W^{(8)}|/(256\,8!)$.
For each side in the given cyclic order the table gives the number of equal segments, an upper bound in \eqref{eq:fold5} and an upper bound for the error. The real side of $P_1$ is handled below.
\[
\begin{array}{c|rrr|rrr}
 &\multicolumn{3}{c|}{P_1}&\multicolumn{3}{c}{P_2}\\
 \text{side}&\#&\text{coefficient}&\text{error}&\#&\text{coefficient}&\text{error}\\\hline
 1&1&-.011&.0001&2&-.012&.0002\\
 2&1&-.020&.0080&3&-.024&.0015\\
 3&1&-.029&.0020&1&-.36&.014\\
 4&1&-.13&.0001&1&-3.1&.0001\\
 5&1&-.18&.0070&4&-.051&.0090\\
 6&1&-.128&.0001&1&-.012&.0021\\
 7&1&-.011&.0001&&&
\end{array}
\]
For clarity, the complete scalar formulas for these inequalities follow. Set $u_0=\min(\Rea w,\Rea q)$, $R=\max(|w|,|q|)$, $r=\min_{0\le t\le1}|w+td|$ (project the origin onto the segment). Put
\begin{align*}
J_k&=e^{-u_0/2}\left(\frac{H_{k+1}}{k+1}-\frac1{k+2}\right)+\frac{2^{-k-3}}{k+3},\\
 C_n&=.423e^{-u_0}(R+n)+R^2J_n+2nRJ_{n-1}+n(n-1)J_{n-2}.
\end{align*}
By \eqref{eq:fold2}, $|g^{(n)}|\le C_n$ for $n\ge2$: split the integral at $1/2$, use $-t-\log(1-t)\le t^2$ before the split and integrate its full $t^k$-moment after pulling out $e^{-u_0/2}$.
Thus the eighth-derivative bounds are $C_8+.375(1/2)_8r^{-8.5}$ and $R C_9+8C_8+.39(1/2)_8r^{-8.5}$, respectively. Here $(c)_n$ denotes the rising factorial.

For the coefficient column substitute into \eqref{eq:fold5} the explicit polynomial
\[
 P(z)=\sum_{j=1}^{80}\frac{(-1)^{j+1}j(H_j-5772156649/10^{10})}{j!}z^j
\]
in place of $g$, and $zP'$ in place of $h$. The errors in \eqref{eq:fold5} are below $2\cdot10^{-6}$. Indeed for $k\le4$ the tail in $g^{(k)}$ on $|z|\le13$ is bounded by $3\cdot81^2\,13^{81-k}/(81-k)!<10^{-22}$; the error in $\gamma$ multiplies $(-1)^k(z-k)e^{-z}$ in absolute value. All vertices and subdivision points are rational pairs. For an alternative to exponentials in the error column use $e^{-b}\le1/(\sum_{l=0}^{32}b^l/l!)$, $b\ge0$. These formulas make the tabulated margins finite scalar arithmetic. For example the longest side of $P_1$ off the real axis, from its second to its third vertex, gives a largest coefficient below $-.0207$ and a remainder below $.00770$.

Finally on $[2,10]$, $g(t)+.375/\sqrt t<0$ at both endpoints by \eqref{eq:fold1}.
For its integrating factor, $S_{1/2}<0$ on $[2,3]$ since $.375(3-1.5)/\sqrt3+3e^{-2}<1$. On $[3,\infty)$ it increases, as follows by differentiating and using the decrease of $t^{5/2}e^{-t}/(t+1.5)$. The maximum of the integrating-factor product is therefore at an endpoint on $[2,10]$. This proves the last edge inequality.

\subsection{Orders outside the first polygon}
For $1\le a\le 3/2$ write
$w_k=k\psi(1+ka)/\Gamma(1+ka)$, $r_2=w_3/w_2$, $Z=xr_2$.
The small-$Z$ inequalities of Lemma~\ref{lem:mid} give $G_a>0$ at every zero with $Z\le .54$.
For $.54\le Z$ Lemma~\ref{lem:mid} gives the alternating-sum upper bound
\[
 G/(x^2 w_2)\le U(Z)=C/Z-1+Z-DZ^2[1-fZ+eZ^2(1-hZ)]
\]
whenever $fZ<1$ and $hZ<1$. Its proof bounds ratios of consecutive coefficients, hence has no separate restriction on $x$. The three choices and the usable endpoints here are
\[
\begin{array}{c|ccccc|c}
 a&C&D&f&e&h& Z_{\max}\\\hline
 {[1,9/8]}&.312&.568&.417&.1155&.264&1.362\\
 {[9/8,5/4]}&.309&.549&.393&.0998&.239&1.311\\
 {[5/4,3/2]}&.301&.510&.369&.0734&.215&1.190
\end{array}
\]
In each row $U''>0$ (the bound $U''>0.30$ in Appendix~\ref{app:order} is independent of $Z$); $U(.54)<-.015$ and $U(Z_{\max})<-.008$. Thus $G<0$ over these intervals.

Below the inner line $|z|\le\sqrt{4.33}<2.081$. For the second and third rows this yields $Z\le r_2(9/8)2.081^{5/4}<1.311$ and $Z\le r_2(5/4)2.081^{3/2}<1.190$, because $r_2$ decreases.
In the first row $D\le\pi/9$ and the radial bound improves to $|z|\le2/(\cos D+\frac14\sin D)\le2$.
To see that $2^a r_2(a)$ decreases, put $u(t)=\psi(1+t)-\psi'(1+t)/\psi(1+t)$. This function increases and $(\log r_2)'=2u(2a)-3u(3a)<-u(3)<-1$. Thus $Z\le2r_2(1)<1.362$.
Combined with \eqref{eq:fold4}, every zero for $2\le x\le10$ is simple and crosses upwards in $a$. The negative sign at small orders and positivity at large orders give precisely one zero. On $10\le x\le12.5$ the second polygon gives
\begin{equation}
                 G_x(a,x)>0\qquad(1\le a\le3/2).                        \label{eq:fold6}
\end{equation}

\subsection{Concavity and monotonicity near the tangency}
Use the reciprocal order $v=1/a$ and write $H(v,L)=a^2G(a,x)$ with $L=\log x$. The proof of the first bifurcation uses the following three bounds.
\begin{align}
 H_{vv}&<-10&& (2/3\le v\le .74,\quad 12.3\le x\le12.5),\label{eq:fold7}\\
 H_v&<-.5&& (.74\le v\le .79,\quad 12.3\le x\le12.5),\label{eq:fold8}\\
 H(v,\log12.5)&<0&& (.79\le v\le1).\label{eq:fold9}
\end{align}
We interpolate in $v$ at the two endpoint arguments and bound the error between them in $L$. The estimates below control the interpolation remainder and the error at the nodes separately.

By the same Mellin formula, now integrated on the imaginary axis,
\begin{equation}
 H(v,L)=\Rea\int_0^\infty\frac{t\psi(1-it)}{\Gamma(1-it)}
                 \frac{e^{-iLvt}}{\sinh(\pi vt)}\dd t.                   \label{eq:fold10}
\end{equation}
The integrand is regular at $t=0$ by continuity and decays exponentially for $v>1/2$. For $v\ge A>1/2$, $0\le L\le\log12.5$, set $d=\pi(A-1/2)$ and
\[
 B_n(A)=1.60\sqrt{n+1}\,d^{-3/2}
 \left(3.7+\frac{.1(n+1.5)}d\right)\left(\frac{4.04}{d}\right)^n .
\]
Then $|\partial_v^n H|/n!\le B_n(A)$.
Indeed $|1/\Gamma(1-it)|\le e^{\pi t/2}/\sqrt{2\pi t}$. From the digamma series,
\[
 |\psi(1-it)|\le\gamma+1+\int_1^\infty\frac{t\,\dd r}{r\sqrt{r^2+t^2}}
 \le1.58+\log(1+2t)\le3.7+.1t.
\]
Expand the reciprocal hyperbolic sine into exponentials with $p_k=(2k+1)\pi$, $k\ge0$. Differentiation yields $|p_k+iL|^n t^n$.
Now $p_kv-\pi/2\ge(2k+1)d$, $|p_k+iL|/(p_kv-\pi/2)\le4.04/d$ and $\sum_{k\ge0}(2k+1)^{-3/2}\le2$.
Integration uses $\Gamma(n+3/2)/n!\le\sqrt{n+1}$, by log-convexity of gamma.
For $A\le v\le B$, the same calculation gives
\begin{equation}
 |\partial_L^2\partial_v^j H|
 \le \frac1{\pi^2}\sum_{l=0}^{\min(2,j)}
 \binom jl\frac{2!}{(2-l)!} B^{2-l}(j+2-l)!B_{j+2-l}(A).              \label{eq:fold11}
\end{equation}
Indeed applying $\partial_L^2$ inserts $-v^2t^2$, and $t^2\le |(p_k+iL)t|^2/\pi^2$.

For interpolation of $\partial_v^jH$ set $s=(v-A)/(B-A)$. Take $n=5,4,5$ respectively for \eqref{eq:fold7}, \eqref{eq:fold8}, \eqref{eq:fold9}.
Use nodes $s_i=(.024,.206,.500,.794,.976)$ for $n=5$ and $(.038,.309,.691,.962)$ for $n=4$.
They are within $0.0005$ of the shifted Chebyshev roots. Their Lebesgue constant is at most
\[
 \Lambda_n=\frac{\sqrt{2n-1}}{1-.001(n-1)^2\sqrt{2n-1}} .
\]
At the exact roots the bound $\sqrt{2n-1}$ follows by discrete cosine orthogonality and Cauchy--Schwarz. Moving the nodes changes each sample by at most $.0005\|p'\|_\infty$ for a polynomial $p$ of degree at most $n-1$, and Markov's inequality on $[0,1]$ gives the stated bound.
The monic node polynomial has supremum at most $(1+.001n^2\Lambda_n)2^{1-2n}$. This follows by subtracting the monic shifted Chebyshev polynomial and interpolating the difference at the moved nodes.
The interpolation remainder is therefore at most
\[
 E=(1+.001n^2\Lambda_n)2^{1-2n}(B-A)^n\frac{(n+j)!}{n!}B_{n+j}(A).
\]
It is less than $19.5,.031,.030$, respectively. Linear interpolation in $L$ between $\log12.3,\log12.5$ incurs, by \eqref{eq:fold11} times $\log^2(12.5/12.3)/8$, errors below $8.0,.046$ for the first two rows.

We specify each comparison polynomial by its Bernstein coefficients of degree $n-1$, so its largest coefficient immediately bounds it from above.
At all nodes $s_i$, the difference between the listed polynomial and $\partial_v^jH$ is below $0.6,0.003,0.001$ in absolute value for $j=2,1,0$, respectively.
\[
\begin{array}{crl}\toprule
 j&x&\text{Bernstein coefficients}\\\midrule
 2&12.3&-593,\ -384,\ -199,\ -108,\ -52\\
 2&12.5&-592,\ -371,\ -183,\ -96,\ -42\\
 1&12.3&-.718,\ -1.560,\ -1.337,\ -1.143\\
 1&12.5&-1.196,\ -1.865,\ -1.536,\ -1.281\\
 0&12.5&-.056,\ -.126,\ -.112,\ -.107,\ -.098\\\bottomrule
\end{array}
\]
Thus the upper bound in each row is its largest coefficient plus $E$ and the nodal error times $\Lambda_n$. Applying \eqref{eq:fold11} between the endpoints proves \eqref{eq:fold7}--\eqref{eq:fold9}. For example the weakest second derivative bound is $-42+19.5+0.6(3.152)+8<-10$.

\paragraph{Evaluation at the interpolation nodes.} For each derivative order $j$ and argument $x$, the last column lists the values of $\partial_v^jH$ from left to right at the interpolation nodes.
\[
\begin{array}{crl}\toprule
 j&x&\text{Nodal values (rounded)}\\\midrule
2&12.3&-573.292,\ -429.136,\ -237.874,\ -109.124,\ -57.914\\
2&12.5&-570.617,\ -420.314,\ -224.972,\ -96.940,\ -47.368\\
1&12.3&-.80976,\ -1.22589,\ -1.29882,\ -1.16501\\
1&12.5&-1.26809,\ -1.56180,\ -1.50671,\ -1.30972\\
0&12.5&-.062354,\ -.095158,\ -.109739,\ -.104589,\ -.098484\\\bottomrule
\end{array}
\]
We give the truncation and approximation bounds used for the nodal evaluations. Let $U_j=\partial_a^jF$ for $1\le j\le3$. Use
\[
 U_j=\sum_{k=1}^{90}\frac{(-x)^k k^j P_j(1+ka)}{\Gamma(1+ka)}+\epsilon_j,\quad
 P_1=-\psi,\quad P_2=\psi^2-\psi',\quad P_3=-\psi^3+3\psi\psi'-\psi'' .
\]
For $k>90$, $k^j|P_j(1+ka)|\le k^6$ by the digamma and polygamma bounds on the positive axis, and $\Gamma(1+ka)\ge k!$. Thus $|\epsilon_j|\le2\cdot91^6(12.5)^{91}/91!<6\cdot10^{-29}$.
The values required are $a^2U_1$, $-a^3(2U_1+aU_2)$ and $a^4(6U_1+6aU_2+a^2U_3)$.
For each $w=1+ka$ shift to $T=w+32$. Use
\[
 D(T)=(T-\tfrac12)\log T-T+\tfrac12\log(2\pi)
       +\sum_{l=1}^{10}\frac{B_{2l}}{2l(2l-1)T^{2l-1}} .
\]
For derivatives of orders $m=0,1,2,3$ the error in $D^{(m)}$ as an approximation to $(\log\Gamma)^{(m)}$ is bounded by
$|B_{22}|(21)_m/[22\cdot21\,T^{21+m}]$, by the positive-real Stirling remainder (differentiate the Binet integral). Subtract the corresponding derivatives of $\sum_{i=0}^{31}\log(w+i)$ to return to $w$. Since $T\ge34$ the individual errors are below $10^{-30}$. On $2\le w\le136$, $|\psi|<5$, $|\psi'|<1$ and $|\psi''|<1$. Inserting the errors into the displayed polynomials bounds each coefficient error, after multiplication by $\Gamma(w)$, by $4\cdot10^{-28}$. Consequently even after the change to $H_{vv}$ the propagated error is below $10^{-16}$, since $\sum_{k\ge1} k^3(12.5)^k/k!=((12.5)^3+3(12.5)^2+12.5)e^{12.5}<7\cdot10^8$. This error is smaller than the margins in all five nodal comparisons.
For evaluation with elementary functions alone, logarithms can be reduced by powers of two to $y\in[1,2]$ and computed as $2\sum (\frac{y-1}{y+1})^{2k+1}/(2k+1)$ with the geometric tail. Exponentials can be reduced to $|y|\le1/2$ and bounded by the ordinary exponential series before repeated squaring.

\end{document}